\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem*{maintheorem}{Main Theorem}
\makeatletter
\renewcommand{\thethm}{\ifnum\value{thm}>26 A\@Alph{\numexpr\value{thm}-26\relax}\else\Alph{thm}\fi}
\makeatother

\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\jumpProof}[1]{\hyperref[#1]{\textup{Proof}}}
\allowdisplaybreaks[1]
\usetikzlibrary{calc}
\newcommand{\A}{\mathcal A}

\title[Frobenius and weighted Domb sums]{On weighted Domb sums and Sun's Conjecture 78}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 28, 2026}
\hypersetup{pdftitle={On weighted Domb sums and Sun's Conjecture 78},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}

\begin{document}
\begin{abstract}
We investigate weighted Domb sums in connection with Sun's Conjecture 78.
The conjecture concerns a normalized dilation at every length,
an explicit congruence modulo the fifth power of an odd prime
and positive integrality. The main structural result identifies
the prescribed quadratic as an exact eigenrow of a five-dimensional
Frobenius operator at three and at all primes greater than five.
The quadratic is orthogonal to every generalized eigenrow of
slope greater than two.
We construct a surface on a quadratic cover and compute a
Frobenius multiplier by residues. Estimates for shifted beta
moments turn the resulting differential identity into a discrete
endpoint. At five we work in an integral lattice. A finite
adjoint recurrence and a first-order telescoping identity on a
triangle evaluate the boundary term. We present a proposed proof
of the three assertions using exact polynomial certificates and
finite calculations at small primes, together with a refinement
for the second normalized digit, including a correction at three.
The mathematical argument remains open to independent review.
\end{abstract}
\maketitle
\vspace{-5pt}\tableofcontents

\section{Introduction}
We consider the three assertions of Sun \cite[pp.~66--67, Conjecture~78]{sun}.
Throughout, $v_p$ is normalized by $v_p(p)=1$, with $v_p(0)=+\infty$.
For a vector or matrix $A$, $v(A)$ denotes the minimum valuation
of its entries when the prime is understood.
For $n\ge0$ let
\[
 B_n=\binom{2n}n,\qquad D_n=\sum_{j=0}^n\binom nj^2 B_j B_{n-j}.
\]
Set $M=-256$, $t_n=B_n^2/M^n$, $D_{-1}=0$,
\[
 P(X)=40X^2+26X+5,\qquad
 S_z(n)=\sum_{k=0}^{n-1}t_k z(k)D_k,\qquad S=S_P .
\]
For every odd prime $p$, with $q_p=(2^{p-1}-1)/p$, the proposed dilation is
\eqref{dilation} below for every $n\ge1$. The additional assertions are
\[
 S(p)\equiv5p^2+2p^3q_p-3p^4q_p^2\pmod{p^5},\qquad
 \frac{256^{n-1} S(n)}{n^2 B_n^2}\in\mathbb Z_{>0}\quad(n\ge2).
\]
The last quotient has the indicated sign since $(-1)^{n-1}M^{n-1}=256^{n-1}$.

Put $N_p(n)=M^{n-1}(S(pn)-p^2S(n))/((pn)^3B_n^2)$. Our proposed argument addresses all three assertions and
also yields a second normalized digit.

\begin{maintheorem}\phantomsection\label{main15}
For every odd prime $p$ and every integer $n\ge1$,
\begin{equation}\label{global15}
 N_p(n)\in\Zp,\qquad N_p(n)\equiv\frac{q_p}{2}D_{n-1}\pmod p .
\end{equation}
For the same primes,
\begin{equation}\label{lastgoal15}
 S(p)\equiv 5p^2+2p^3q_p-3p^4q_p^2\pmod{p^5}.
\end{equation}
For every integer $n\ge2$,
\begin{equation}\label{pos15}
        \frac{256^{n-1}S(n)}{n^2 B_n^2}\in\mathbb Z_{>0}.
\end{equation}
\hfill\jumpProof{pfmain15}
\end{maintheorem}

There is no restriction on $v_p(n B_n)$. The core of the proof
has two parts. First, Theorem~\ref{eigen15} shows that the
prescribed weight is an exact eigenrow of the five-dimensional
transfer at three and at every prime greater than five. This
implies orthogonality to the entire subspace of slopes greater
than two. At five we use a
separate lattice. Second, Section~\ref{lastsec15} evaluates the
boundary term by a shifted triangular sum. Its linear
term requires a separate calculation at the upper boundary.
The polynomial certificates are verified over the rationals.
Theorem~\ref{secondprec15} gives a congruence modulo $p^2$
for $N_p(n)$, with a correction at three. The interval of primes
in the reproducibility section serves as a check on the formulas.

\subsection*{A refinement and a numerical example}
The correction at three affects just two classes. We record
the full statement here for use in the proof. For any odd
prime we put $r_p(X)=-128q_p+64p(2X+1)q_p^2$ and write
$r=r_p$ when the prime is fixed.
\begin{thm}\label{secondprec15}
For every odd prime $p$ and all positive integers $n$,
\begin{equation}\label{twodigits15}
 N_p(n)\equiv
 \left(\frac{q_p}{2}-\frac{p(2n+1)q_p^2}{4}\right)D_{n-1}
 -3\,{\bf1}_{p=3,\ n\not\equiv1\bmod3}\pmod{p^2}.
\end{equation}
\hfill\jumpProof{pfsecond16}
\end{thm}
For instance, $D_1=4$ and $q_3=1$ give
$N_3(2)=63815797/536870912\equiv(1/2-15/4)4-3\equiv2\bmod9$.
This length tests both the correction and a nonunit central
coefficient. At $n=1$ the correction vanishes, and
$4p^3 N_p(1)=S(p)-5p^2$. Thus the second digit also recovers
the prime evaluation for every odd prime.

\subsection*{The integral transfer}
At a prime $p\ge7$ write $\Lambda=\Zp[X]_{\le4}$, $q_p=(2^{p-1}-1)/p$ and
\[
 \mathcal O_r(z)\quad\Longleftrightarrow\quad
 (p^{-r}A_p)^j z\in\Lambda \ \text{ for all }j\ge0 .
\]
The operator below has an explicit construction in Section~\ref{dred}.
\begin{thm}[Domb transfer]\label{trans}
There is an integral linear operator $A_p$ on $\Lambda$ such that for $z\in\Lambda$ and $n\ge1$,
\begin{align*}
 S_z(pn)&=S_{A_p z}(n)+n^3t_n E_z(n),\\
 E_z(n)&\equiv\rho_z D_{n-1}\pmod{p^4},\qquad \rho_z\in p^3\Zp .
\end{align*}
The functions $E_z$ and scalars $\rho_z$ are integral and linear in $z$.
\hfill\jumpProof{prooftrans}
\end{thm}
\begin{thm}[Exact tests at one prime]\label{tests}
Let $p\ge7$ be prime. For $r=2,3$ and $z\in\Lambda$,
\[
 \left(\forall n\ge1,\quad v_p(S_z(n))\ge r v_p(n)+2v_p(B_n)\right)
 \quad\Longleftrightarrow\quad \mathcal O_r(z).
\]
Put $w=(A_p P-p^2P)/p^4$. The assertion
\begin{equation}\label{dilation}
 \frac{M^{n-1}(S(pn)-p^2 S(n))}{(pn)^3B_n^2}
 \equiv \frac {q_p}2 D_{n-1}\pmod p\qquad(n\ge1)
\end{equation}
is equivalent to the simultaneous conditions
\[
 \rho_P\equiv M p^3 q_p/2\pmod{p^4},\qquad \mathcal O_3(w).
\]
Each orbit test uses at most four nontrivial initial iterates and the cyclic minimal polynomial over $\mathbb Q_p$.
\hfill\jumpProof{prooftests}
\end{thm}

\subsection*{An exact pairing}
For $p\ge7$ identify a polynomial of degree at most four with its coefficient row in ascending order. Write $F$ for the matrix of $A_p$ acting on the right, $U_0=p^{-2}F$ and $\chi=(\frac{10}{p})$. A primitive row has at least one unit coordinate. We also use
these matrix conventions at three, where the transfer is constructed
in Section~\ref{sec3new}. The slope of a generalized eigenrow is
the valuation of its eigenvalue, extended from $v_p$.
\begin{thm}[Exact isometry]\label{pairing10}
There is a nondegenerate symmetric form $[\ ,\ ]$ independent of $p$, explicitly constructed in Section~\ref{ortho}, such that
\[
 [xU_0,yU_0]=[x,y],\quad [P,P]=640,\qquad \det U_0=\chi .
\]
In particular there is a primitive $z\in\Lambda$ with $zF=\chi p^2z$. For such $z$ and every $n\ge1$,
\begin{align*}
 v_p(S_z(n))&\ge 2v_p(n B_n),\\
 \frac{S_z(pn)-\chi p^2 S_z(n)}{p^3 n^3t_n}
   &\equiv (\rho_z/p^3)D_{n-1}\pmod p .
\end{align*}
\hfill\jumpProof{pfpairing10}
\end{thm}

\subsection*{The quadratic weight and a split surface}
For the geometric calculation let $z=-256w$ and $\theta=z\,d/dz$.
Use independent coordinates $a,b,u,v,Y$ and put
\begin{align*}
 M_*&=a(1-a)b(1-b)u(1-u)v(1-v),\\
 f_z&=1+za(1-b)uv,\qquad g_z=1+zb(1-a)uv,\\
 Q_z&=M_*f_zg_z,\qquad F_z=Y^2-Q_z,\qquad Q=Q_1,\quad F=F_1,\\
 \omega&=da\wedge db\wedge du\wedge dv,\qquad \Omega_z=\omega/\sqrt{Q_z}.
\end{align*}
The subscript on $M_*$ distinguishes this polynomial from the original
base $M=-256$. For forms on the five coordinates let $\mathcal A_-$ denote
the average of pullbacks by the group generated by the exchanges of
$a,b$ and of $u,v$, the simultaneous replacement of $a,b$ by $1-a,1-b$,
and $Y\mapsto-Y$, each pullback weighted by the determinant of its
linear part. For triples $X,Z$ with $X\cdot Z$ invertible write
\[
 \Psi(X,Z)=
 \frac{dX_1\wedge dX_2\wedge dX_3}{(X\cdot Z)^3}
 \wedge\bigl(Z_1\,dZ_2\wedge dZ_3-Z_2\,dZ_1\wedge dZ_3
                +Z_3\,dZ_1\wedge dZ_2\bigr).
\]
The form identities in the following theorem are over $\mathbb Q$. Brackets around a
form denote its class modulo differentials of regular forms on the
indicated open variety.

\begin{thm}[A split surface and the weight $40X^2+26X+5$]\label{surface15}
There are explicit polynomial triples $X,Z$ with $X\cdot Z=F$ and
\[
 X=(au-1,bv-1,Y-(1-a)(1-b)uv).
\]
The vanishing of $X$ parametrizes one of two rational sheets of
$F=0$ over $au=bv=1$. On $F\ne0$ one has
\[
 \left[\left.P(\theta)\frac{\omega\wedge dY}{F_z}\right|_{z=1}\right]
        =48\,\bigl[\mathcal A_-\Psi(X,Z)\bigr].
\]
On $Y_+^2=Q$ with $Q$ inverted the corresponding residue identity is
\[
 \left[\left.P(\theta)\Omega_z\right|_{z=1}\right]
        =96\left[\operatorname{Res}_{Y=Y_+}\mathcal A_-\Psi(X,Z)\right].
\]
Here $\sqrt{Q_z}$ specializes to $Y_+$. The derivatives are taken at fixed
$a,b,u,v$ and, in the first formula, fixed $Y$.
The proof uses a finite polynomial certificate over the rationals.
\hfill\jumpProof{pfsurface15}
\end{thm}

\section{Proof strategy and dependencies}
The weight $P$ enters the proof twice. The algebraic surface
determines its image under the transfer exactly, leaving an
endpoint at every integer length. The adjoint of the finite
recurrence evaluates that endpoint modulo the required power of
$p$. The two arguments meet only after the coefficient identity
has been established. At five the usual reduction would require
division by a nonunit. A lattice argument takes its place.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\footnotesize,
 bx/.style={draw,rounded corners,align=center,text width=38mm,minimum height=11mm},
 goalnode/.style={bx,thick,fill=black!6}]
\node[bx] (a) {Split surface\\Theorem~\ref{surface15}};
\node[bx,right=5mm of a] (b) {Frobenius and residue\\\eqref{class15}};
\node[bx,right=5mm of b] (c) {Beta coefficients\\Lemma~\ref{shift15}};
\node[bx,below=7mm of b] (d) {Endpoint expansion\\Lemma~\ref{asy15}};
\node[bx,left=5mm of d] (e) {Scalar quotient\\Section~\ref{ortho}};
\node[bx,right=5mm of d] (f) {Lattice at five\\Section~\ref{fiveL15}};
\node[goalnode,below=7mm of e] (g) {Exact eigenrow\\Theorem~\ref{eigen15}};
\node[goalnode,below=7mm of d] (h) {Positive integrality\\and \eqref{atone15}};
\node[goalnode,below=7mm of f] (i) {Normalized law\\at five};
\draw[->] (a)--(b);\draw[->] (b)--(d);\draw[->] (c)--(d);
\draw[->] (d)--(g);\draw[->] (e)--(g);\draw[->] (d)--(i);
\draw[->] (f)--(i);\draw[->] (g)--(h);\draw[->] (i)--(h);
\end{tikzpicture}
\end{center}
The positivity argument and the prime two are treated in Section~7.
To pass from the eigenrow to the explicit congruence we evaluate
the second solution in a short Domb block. The argument in
Section~\ref{lastsec15} proceeds from the finite adjoint
\eqref{adjoint15} to the harmonic sum \eqref{evaldouble15}.
At the two small primes one can evaluate $S(p)$ directly.
To obtain the result at arbitrary lengths for $p=3,5$,
Section~\ref{compact16} uses two exact matrices and bounds the
infinite tails in coefficient norm. In particular a check at bounded
length alone does not enter the argument.
The notation $F$ for a polynomial on the cover is local to the
geometric construction. Products of the form $PF$ always use the
matrix acting on rows. We write $(u)_j=\prod_{i=0}^{j-1}(u+i)$
for the rising factorial, with $(u)_0=1$. In the binary argument
$\sigma(n)$ denotes the number of ones in the binary expansion of
$n$, so $v_2(B_n)=\sigma(n)$ by the factorial valuation formula.
\section{Factorial blocks}
For the transfer argument assume $p\ge7$. We use restricted series over $\Zp$, namely power series with coefficients tending to zero in the $p$-adic norm as the total degree tends to infinity. Write $\A=\Zp\langle X\rangle$. Norms are suprema of coefficient norms. We say a series satisfies (F) if it is a convergent sum of polynomial terms indexed by $j\ge0$ of degrees at most $j$ with coefficients of valuations at least $\lambda(j)=\max\{j/3,\min(j,4)\}$. In particular terms indexed by $j\ge4$ vanish modulo $p^4$. Property (F) is preserved under sums, products and affine substitutions with integral coefficients, by adding the degree bounds and valuations, since $\lambda$ is subadditive.

\begin{lemma}\label{fac}
Each of the following ratios, on its indicated nonnegative integer domain, has a restricted expansion satisfying (F):
\[
 \frac{\binom{pu}{pv}}{\binom uv}\quad(0\le v\le u),\qquad
 \frac{B_{pu+i}}{B_u}\quad(0\le i<p),\qquad c^{(p-1)u}\quad(c\in\Zp^\times).
\]
The complete factorial ratios are $1$ modulo $p$.
\end{lemma}
\begin{proof}
Set $G(x)=\prod_{i=1}^{p-1}(1+px/i)$. In $\log G(x)$ the coefficient of $x^s$, $s\ge1$, is
\[
 \frac{(-1)^{s-1}p^s}{s}\sum_{i=1}^{p-1}i^{-s}.
\]
The sum is zero modulo $p$ for $s<p-1$ by cyclicity of the multiplicative group. Summing $x^s$ from $0$ to $u-1$ raises degree to $s+1$ and costs at most $\lfloor\log_p(s+1)\rfloor$ digits, by writing powers as integral combinations of falling factorials and summing $(x)_{\underline i}$ to $(u)_{\underline{i+1}}/(i+1)$. For $s<p-1$ the new valuation is at least $s+1$. For $s\ge p-1$ it is at least
\[
 s-v_p(s)-\lfloor\log_p(s+1)\rfloor
 \ge (1-3/p)(s+1),
\]
because $\lfloor\log_p m\rfloor\le m/p$ and $s+1\ge p$. By cancellation of multiples of $p$, the logarithm of the binomial ratio is the difference of the summed logarithms at $u,v,u-v$. Every term has degree bound at least two. Exponentiation at total bound $j$ costs at most $j/(2(p-1))$ digits from the factorial. For $j\ge8$ the resulting valuation is at least $(1-3/7-1/12)j=41j/84$, which rounds up to at least four and also exceeds $j/3$. For $j\le7$ there is no factorial loss. The summed logarithms have valuation at least their degree bound for these indices, except possibly at $p=7$, $s=6$, where the bound is seven and the valuation at least five. This proves (F). For the incomplete central ratio multiply the complete ratio at $2u,u$ by
\[
 \prod_{h=1}^i\frac{2(2pu+2h-1)}{pu+h}.
\]
The denominators expand in powers of $pu$ and preserve the estimate. The expansion of $(1+(c^{p-1}-1))^u$ has valuation at least $j-v_p(j!)$ at binomial index $j$, which dominates $\lambda(j)$ since there is no factorial loss for $j<7$.
\end{proof}

\section{Domb moments and unrestricted block expansion}
We now reuse $a$ as a nonnegative integer variable. Set $D_i=0$ for $i<0$, $F_i(a)=(a)_{\underline i}^2D_{a-i}$ for $i\ge0$ using falling factorials, and $w_a(u)=\binom au^2 B_u B_{a-u}$ for $0\le u\le a$. We assign weight $2j$ to $F_j(a)$ and weight one to $a$.

\begin{lemma}\label{moment}
The sum of $w_a(u)$ times a polynomial of total degree at most $j$ in $a,u$ is an integral polynomial combination of $F_i(a)$ of weight at most $j$ over $\Zp$. Also, with $Q(a)=2(2a+1)(5a(a+1)+2)$,
\[
 (a+1)^3D_{a+1}=Q(a)D_a-64a^3 D_{a-1}\quad(a\ge0).
\]
\end{lemma}
\begin{proof}
We derive the recurrence from generating functions. Let $M_j(a)=\sum_u w_a(u)u^j$, $G(x)=\sum_{u\ge0}B_u x^u/u!^2$ and $\theta=x\partial_x$. Then $M_j(a)=a!^2[x^a]G\theta^jG$ and $\theta^3G=x(4\theta+2)G$ by coefficient ratios. Thus for $j\ge3$, $a>0$,
\[
 M_j(a)=a^2\sum_{i=0}^{j-3}\binom{j-3}i
       (4M_{i+1}(a-1)+2M_i(a-1)).
\]
Symmetry gives $M_1=aD_a/2$, so $M_3=2a^3D_{a-1}$. Expanding $(a-u)^3$ gives $2M_3=-a^3D_a/2+3a M_2$, hence $M_2=a^2(D_a+8D_{a-1})/6$, also at zero. Since $a^2F_i(a-1)=F_{i+1}(a)$, induction proves the weight bound. To check the recurrence use the fifth moment. Inserting the expressions for $M_4,M_5$ above gives
\[
 \sum_{i=0}^5\binom5i a^{5-i}(-1)^i M_i-M_5
 =\frac{a^2}6\left(a^3 D_a-Q(a-1)D_{a-1}+64(a-1)^3D_{a-2}\right).
\]
The left side is zero by symmetry. Taking $a\ge1$ gives the recurrence.
\end{proof}

Fix $z\in\Lambda$ and write $Y(n)=S_z(pn)$.
\begin{lemma}\label{block}
For every $a\ge0$, the quotient $(Y(a+1)-Y(a))/t_a$ is a convergent sum of polynomial combinations of $F_i(a)$ indexed by $j\ge0$ with weight at most $j$ and coefficient valuations at least $\lambda(j)=\max\{j/3,\min(j,4)\}$.
\end{lemma}
\begin{proof}
For the first block, write $D_{pa+i}=u_i D_{pa}+v_iD_{pa-1}$, starting with $(u_0,v_0)=(1,0)$, $(u_{-1},v_{-1})=(0,1)$. Apply Lemma~\ref{moment} at the successive indices $pa+1,\ldots,pa+i$ for $0\le i<p$. The coefficients are rational functions of $pa$ with unit denominators there, and each $v_i$ with $i\ge0$ contains $(pa)^3$ from the first step. Lemma~\ref{fac} and expansion in $pa$ therefore give
\[
 \frac{Y(a+1)-Y(a)}{t_a}
 = X(a) D_{pa}+(pa)^3 Z(a)D_{pa-1},
\]
where $X,Z$ satisfy (F). Indeed multiply each coefficient by $z(pa+i)t_{pa+i}/t_a$ and sum, extracting $(pa)^3$ in the second case before expanding.

In $D_{pa}$ the indices $pu$ give $w_a(u)$ times a product of complete ratios from Lemma~\ref{fac}. For the other indices and for $D_{pa-1}$ consider, at $a\ge1$, $0\le u<a$, $0\le i<p$,
\[
 V_i=\frac{w_{pa-1}(pu+i)}{w_{a-1}(u)} .
\]
The two central ratios satisfy (F) by Lemma~\ref{fac} at $(u,i)$ and $(a-1-u,p-1-i)$. The ordinary binomial ratio before squaring is
\[
 (-1)^i
 \prod_{\substack{1\le h\le pu+i\\p\nmid h}}(1-pa/h),
\]
by cancellation in the product for $\binom{pa-1}{pu+i}$. Its complete factors have product $\prod_{l=0}^{u-1}G(l-a)/G(l)$ with $G$ from Lemma~\ref{fac}. The proof there applies by subtracting summed logarithms at $u-a,-a,u$ (the summation identity for polynomials holds also at negative integers). The last $i$ factors expand in $pa,pu$. Thus $V_i$ satisfies (F).

For $1\le i<p$ let $k=pa-pu-i$. Cancelling the factorials gives
\[
 w_{pa}(pu+i)=p^2a^2 w_{a-1}(u)V_i\,\frac{2(2k-1)}{k^3}.
\]
The last fraction expands in $pa,pu$ with unit denominator. Apply Lemma~\ref{moment} to each term. For sums at $a-1$, the factor $a^2$ moves $F_j(a-1)$ to $F_{j+1}(a)$ and costs two units of weight paid for by $p^2$. For the shifted block $(pa)^3 Z(a)$ the remaining $pa$ pays for the extra degree as well. The formulas extend to zero by the zero convention. Since every $F_i(a)$ is integral at nonnegative integers, the estimates give uniform convergence.
\end{proof}

\section{Cubic divisibility and shifted remainders}
\begin{lemma}\label{cubic}
For $p\ge7$ and every $a\ge1$,
\[
 D_{pa}-D_a\in p^3a^3\Zp .
\]
\end{lemma}
\begin{proof}
Let $e=v_p(a)$. If $p\nmid j$, then $\binom{pa}j$ is divisible by $p^{e+1}$ by extracting $pa/j$. For each of the first $e+1$ levels the residues of $j,pa-j$ are nonzero and complementary, so exactly one exceeds the midpoint. Hence $v_p(B_jB_{pa-j})\ge e+1$ and this part of the sum suffices termwise.

Let $g(X)$ denote the restricted series for $\sum_{\ell=0}^{X-1}\log G(\ell)$ in Lemma~\ref{fac}. All its coefficients lie in $p^3\Zp$. For the linear term of $\log G$ use
$2\sum_{i=1}^{p-1}1/i\equiv-p\sum_{i=1}^{p-1}1/i^2\equiv0\bmod p^2$ by pairing. The remaining bounds follow directly from that lemma. Also $g$ is odd since $G(-1-X)=G(X)$ and $g(0)=0$, first on integers by the difference identity and then as a series by uniqueness. Indeed a nonzero series has isolated zeros near zero by its first nonzero term.

For $j=pu$ write $v=a-u$. The ratio of the corresponding binomial coefficient to $\binom au$ has logarithm $g(u+v)-g(u)-g(v)$. Every odd monomial difference is divisible by $uv(u+v)$ in the polynomial ring. The logarithm for the two central factors together is $f(u)+f(v)$, where $f(X)=g(2X)-2g(X)$ is odd and has order at least three. If $d=\min(v_p(u),v_p(v))$, then each odd power sum of degree at least three is divisible by $p^{2d}(u+v)$. We take $v_p(0)=+\infty$. Thus the complete ratio $w_{pa}(pu)/w_a(u)$ differs from one by a multiple of $p^{3+2d+e}$ by exponentiation. Finally $v_p\binom au\ge e-d$ by extracting $a/u$ or $a/v$ at the index of smaller valuation. This proves the claimed bound.
\end{proof}

The following argument distinguishes analytic multiples of $D_a$ from those of a shifted sequence, using two approaches to each nonnegative integer in the $p$-adic topology.
\begin{lemma}\label{analytic}
The block of Lemma~\ref{block} has an expansion
\[
 \frac{Y(a+1)-Y(a)}{t_a}=C_0(a) D_a+L_1(a)a^3D_{a-1}
\]
with $C_0,L_1$ restricted. The weight and valuation bounds of that lemma hold, assigning weight three to $a^3D_{a-1}$.
\end{lemma}
\begin{proof}
For $i\ge2$ the recurrence gives
\[
 64(a-i+1)F_i(a)=Q(a-i+1)F_{i-1}(a)-(a-i+2)^5 F_{i-2}(a).
\]
In each polynomial term process $i$ in decreasing order, dividing its multiplier by $a-i+1$ and retaining the constant remainder. At $i=1$ divide by $a$ and keep the multiple of $aF_1(a)=a^3D_{a-1}$ as such. This is integral and does not raise weight. Summation gives the asserted expression plus a tail $\sum_{i\ge1}c_iF_i(a)$, $c_i\to0$ in $\Zp$. We prove that all these constants vanish.

Fix $j\ge0$ and put $a=j+u$ with $u=m_0 p^k$, $m_0=1,2$, and $k\to\infty$. For each fixed $\ell\ge0$, the Domb recurrence expresses $D_{u+\ell}$ as an analytic multiple of $D_u$ plus $O(u^3)$ near zero. Here and below $O(u^3)$ means bounded after division by $u^3$ along both sequences. Indeed the coefficient of $D_{u-1}$ contains $u^3$, and the denominators $(u+1)^3,\ldots,(u+\ell)^3$ are invertible as analytic germs over $\mathbb Q_p$ at zero. The same applies to $D_{pu+\ell}$ by Lemma~\ref{cubic}, replacing $D_{pu}$ by $D_u$. As $t_{pa+i}/t_a$ is analytic by Lemma~\ref{fac}, the block on the left, the two unshifted expressions on the right and all $F_i$ for $i\le j$ have this form with a common choice of germs for the two sequences. For $j=0$ the term $a^3 D_{a-1}$ itself is $O(u^3)$. Consequently
\begin{equation}\label{tail}
 \sum_{i>j} c_i F_i(j+u)=T_j(u)D_u+O(u^3)
\end{equation}
for an analytic germ $T_j$.

The left side is divisible by $u^2$ in $\Zp$. For fixed $r\ge0$ the recurrence run backwards gives
\[
 D_{u-1-r}=64^{-r}D_r D_{u-1}+o(1).
\]
Indeed the coefficient of $D_u$ contains $u^3$ at the first step. For the other coefficient evaluate the backwards recurrence at zero, using $Q(-1-r)=-Q(r)$, which gives the displayed rescaled forward recurrence. Denominators at fixed negative offsets are nonzero over $\mathbb Q_p$. Thus after division by $u^2$ the left side of \eqref{tail} equals
\[
 \Gamma_j D_{u-1}+o(1),\qquad
 \Gamma_j=j!^2\sum_{r\ge0}c_{j+1+r}(r!)^2D_r/64^r .
\]
Here take $D_j=0$ for $j<0$. For the summand with $i=j+1+r$ the exact identity is
\[
 \frac{F_{j+1+r}(j+u)}{u^2}
 =\prod_{h=1}^{j}(u+h)^2\prod_{h=1}^{r}(u-h)^2 D_{u-1-r}.
\]
For fixed $r$, the coefficient of $D_{u-1}$ in the backward
recurrence has limit $b_r$, where $b_{-1}=0$, $b_0=1$ and
\[
 64(r+1)^3 b_{r+1}=Q(r)b_r-r^3 b_{r-1}.
\]
Thus $64^r b_r=D_r$. The product on the right of the first
display stays integral for every $r$, including $r\ge u$ when
it vanishes.
Here $o(1)$ tends to zero $p$-adically. Passage through the sum is valid since $F_i(j+u)/u^2$ is integral for $i>j$ and $c_i\to0$.

Digit factorization gives $D_{pA+i}\equiv D_A D_i\bmod p$ for $0\le i<p$. In the defining sum only digitwise admissible indices of the ordinary binomial survive by Lucas' theorem. The central factors split as well, giving zero whenever doubling causes a carry. For $D_{p-1}$ only the middle term survives, giving $1\bmod p$. Thus
\[
 (D_u,D_{u-1})\equiv (D_{m_0},D_{m_0-1})\pmod p .
\]
Since $D_{p^k}$ is a unit, \eqref{tail} forces $T_j$ to have order at least two at zero. If $\beta_j=[u^2]T_j$, comparison gives $\Gamma_j D_{u-1}-\beta_jD_u=o(1)$ along both sequences. Their two rows reduce modulo $p$ to $(4,1),(28,4)$, of determinant $-12$. Their inverses as a two-row matrix are uniformly bounded, so $\Gamma_j=\beta_j=0$. For any $N\ge1$ take the greatest $i$ with $c_i\not\equiv0\bmod p^N$, if one exists. The equation $\Gamma_{i-1}/((i-1)!)^2=0$ contradicts this choice. Hence every $c_i$ is zero, and removing them preserves the bounds on the two other terms.
\end{proof}

\section{Endpoint differences and finite dimension}\label{dred}
\begin{proof}[Proof of Theorem~\ref{trans}]\phantomsection\label{prooftrans}
Write $H(a)=4(2a+1)^2/M$. For polynomial multipliers $Y_1,R_1$ put
\[
 J_n=t_n(n^5Y_1(n)D_n+n^3R_1(n)D_{n-1}).
\]
Since $t_{a+1}/t_a=H(a)/(a+1)^2$, the quotient $(J_{a+1}-J_a)/t_a$ has coefficients on $D_a,a^3D_{a-1}$ given respectively by
\begin{align*}
 C_*&=H(a)(Q(a)Y_1(a+1)+(a+1)R_1(a+1))-a^5Y_1(a),\\
 L_*&=-64H(a)Y_1(a+1)-R_1(a).
\end{align*}
At weight $k\ge5$ the two leading coefficients of degrees $k,k-3$ depend on the coefficients of $Y_1,R_1$ of degrees $k-5,k-3$ by the matrix
\[
 \begin{pmatrix}20h_0-1&h_0\\-64h_0&-1\end{pmatrix},
 \qquad h_0=16/M=-1/16,\qquad\det=5/2 .
\]
Use its integral inverse in descending weights in each polynomial term of Lemma~\ref{analytic}. For weights four and three eliminate the remaining $L_*$ coordinates with $R_1$ alone using the unit pivot $-1$. The outcome is a sum of endpoint differences and a polynomial of degree at most four times $D_a$. All transformations are linear and preserve coefficient valuation bounds. The resulting sums therefore converge in coefficient norm to restricted $Y_1,R_1$ and a polynomial $A_p z\in\Lambda$.

Now sum from $a=0$ to $n-1$. Since $J_0=0$ we obtain the formula with $E_z(n)=n^2Y_1(n)D_n+R_1(n)D_{n-1}$. Only weights at least three contribute to the endpoint and terms indexed by $j\ge4$ vanish modulo $p^4$. For $j=3$ only a constant of $R_1$ occurs, divisible by $p^3$. Taking $\rho_z=R_1(0)$ proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tests}]\phantomsection\label{prooftests}
First, suppose $S_z(n)\in p^l n^r t_n\Zp$ for $1\le n\le7$. Successive differences divided by $t_a$ give $D_a z(a)\in p^l\Zp$ for $a=0,\ldots,6$. This holds even when $t_a$ is a nonunit since $(a+1)^r t_{a+1}/t_a=(a+1)^{r-2}H(a)$ is integral. The seven rows
\[
 (D_a,aD_a,a^2D_a,a^3D_a,a^4D_a,a^3D_{a-1})\qquad(0\le a\le6)
\]
have maximal minors with greatest common divisor $2^{18}3^5\cdot5$ by direct evaluation using
$D_0,\ldots,D_6=1,4,28,256,2716,31504,387136$.
Thus even an additional sixth coordinate is detected.

Suppose the valuation bound holds for $z$. By Theorem~\ref{trans} at $pn$ and $v_p(B_{pn})=v_p(B_n)$ it implies
\[
 v_p(S_{A_pz}(n))\ge r+r v_p(n)+2v_p(B_n)
\]
because $r\le3$. The seven tests imply $A_pz\in p^r\Lambda$. The same valuation bound now holds for $A_p z/p^r$, proving the orbit assertion by iteration.

Conversely let all iterates be integral. Prove the valuation bound by induction on $n$ simultaneously for all iterates. It is immediate at one, and at $n=pa$ follows by Theorem~\ref{trans} and induction for the next iterate at $a$. For $n=pa+i$ with $1\le i<p$, put $c=(p-1)/2$. The incomplete product of Lemma~\ref{fac} gives
\[
 v_p(B_n)=
 \begin{cases}
 v_p(B_a)& i\le c,\\
 1+v_p((a+1)B_{a+1})& i>c ,
 \end{cases}
\]
since $(a+1)B_{a+1}=2(2a+1)B_a$. In the first case add terms starting at $pa$, with zero starting sum for $a=0$. In the second subtract terms starting at $p(a+1)$, using the multiple-of-$p$ argument at the smaller index $a+1<n$. In each case the displayed formula supplies the required valuation in every added or subtracted term, and $r\ge2$ supplies it at the endpoint.

To treat \eqref{dilation}, put $b_0=A_pP-p^2P$, $\delta=\rho_P-Mp^3q_p/2$. By Theorem~\ref{trans} the assertion is equivalent to
\[
 S_{b_0}(n)+\delta n^3t_nD_{n-1}\in p^4 n^3 t_n\Zp\qquad(n\ge1).
\]
Take successive differences at $n=1,\ldots,7$ starting at zero and divide by $t_a$. Modulo $p^4$ this gives
\[
 (b_0(a)+\delta(a+1)H(a))D_a-\delta a^3 D_{a-1}\equiv0 .
\]
The minors force $\delta\in p^4\Zp$ and $b_0\in p^4\Lambda$. After division by $p^4$ the remaining condition is exactly the bound with $r=3$ for $w$. These implications reverse, proving the second equivalence.

Finally let $T=p^{-r}A_p$. The zero vector passes automatically. For a nonzero vector let $d\le5$ be the dimension of its cyclic span. If all iterates are integral their $\Zp$-span is a finitely generated free submodule, stable under $T$. Its characteristic polynomial is integral and equals the cyclic minimal polynomial by degree. Conversely, integrality of that polynomial and of the first $d$ vectors including the initial one gives all iterates by the recurrence. This proves the stated finite test.
\end{proof}

\section{The sign and the prime two in Conjecture 78}
For clarity the expression in the last clause of that conjecture is $256^{n-1}S(n)/(n^2 B_n^2)$ for $n\ge2$. We give the positivity argument and a short proof of integrality at two. Set $R(x)=16(x^2+x/2+1/4)/(x+1)^2$. The recurrence gives $D_{k+1}/D_k\le R(k)$ by induction. At zero both sides equal four, and for $k\ge1$ one has
\[
 (k+1)^3R(k)-Q(k)+64k^3/R(k-1)=18k(k-1)/(4k^2-6k+3)\ge0 .
\]
Moreover,
\begin{align*}
 &256(k+1)^2P(k)-4(2k+1)^2 R(k)P(k+1)\\
 &\qquad=\frac{16(2k+3)}{(k+1)^2}
 (160k^4+392k^3+280k^2+66k+3)>0.
\end{align*}
Hence the alternating summands decrease in absolute value and $S(n)>0$.

By grouping four indices in pairs and using Vandermonde's identity, $D_k$ equals the sum of the squares of all multinomial coefficients in four variables at degree $k$. Modulo four this counts the odd coefficients. By Frobenius their number is $4^{\sigma(k)}$, since each binary digit equal to one is assigned to exactly one variable. Thus $4\mid D_k$ when $k\ge1$. The denominator has binary valuation $2+2\sigma(n-1)$ by $nB_n=2(2n-1)B_{n-1}$. The last summand has at least this valuation. For earlier summands use $8d+2\sigma(k)\ge2+2\sigma(n-1)$ with $d=n-1-k\ge1$ by subadditivity. This proves the claim at two.

\section{Two neighboring Domb numbers}
For $u+v=a$ set $W_a(u)=\binom au^2 B_u B_v$. Write $H_i=\sum_{j=1}^i1/j$.
\begin{lemma}\label{neigh}
For every odd prime $p$ and $a\ge1$,
$D_{pa-1}\equiv64^{(p-1)a}D_{a-1}\pmod{p^2}$.
For $a\ge0$ put $F(a)=(B_{pa}/B_a)^2 D_{pa}$. Then
\[
 F(a)\equiv D_a+
 \begin{cases}0&p\ge5,\\9a\sum_{u+v=a}uv\, W_a(u)&p=3\end{cases}
 \pmod{p^3}.
\]
\end{lemma}
\begin{proof}
Write $G(l)=\prod_{h=1}^{p-1}(1+pl/h)$, $I(b)=\prod_{0\le l<b}G(l)$.
Separating the multiples of $p$ gives $(pb)!=p^b b!((p-1)!)^b I(b)$.
Since $H_{p-1}\equiv0\bmod p$, each $G(l)$ is $1$ modulo $p^2$.
For $p\ge5$ the sum of inverse squares vanishes modulo $p$ by scaling by a unit whose square differs from one. Also
$2H_{p-1}=\sum_{h=1}^{p-1}p/(h(p-h))\equiv0\bmod p^2$.
The quadratic coefficient is $(H_{p-1}^2-\sum h^{-2})/2$. Hence $G(l)\equiv1\bmod p^3$.

In $D_{pa}$ every index $pu+i$ with $0<i<p$ gives a multiple of $p^3$.
Indeed the ordinary binomial contains $p$ by $\binom{pa}j=(pa/j)\binom{pa-1}{j-1}$, and one of the two central factors has a carry in its last digit. For the remaining terms, $\binom{pa}{pu}/\binom au=I(a)/(I(u)I(v))$ and $B_{pu}/B_u=I(2u)/I(u)^2$. This proves the second formula for $p\ge5$. At three,
\[
 G(l)=1+9l(l+1)/2,\qquad I(b)\equiv1+3(b^3-b)/2\pmod{27},
\]
by summing $l(l+1)$ and dropping products of two multiples of nine.
The ratios become $1+9auv/2$ and $1+9u^3$ modulo $27$. After multiplication by $(B_{3a}/B_a)^2$ the multiplier is
$1+9(2a^3+auv+u^3+v^3)\equiv1+9auv\bmod27$.

For $D_{pa-1}$ write the indices as $pu+i,pv+p-1-i$, with $u+v=a-1$. The product $\prod_{h=1}^{pu+i}(pa-h)/h$ gives
\[
 \binom{pa-1}{pu+i}/\binom{a-1}u\equiv(-1)^i(1-paH_i)\pmod{p^2}.
\]
The multiples of $p$ cancel the denominator binomial and complete unit intervals contribute only the sign, by $H_{p-1}\equiv0\bmod p$.
Set $c=(p-1)/2$. For $i\le c$ the ratio $B_{pu+i}/B_u$ is
\[
 \frac{B_{pu}}{B_u}
 \frac{\prod_{h=1}^{2i}(2pu+h)}{\prod_{h=1}^i(pu+h)^2}
 \equiv B_i(1+2pu(H_{2i}-H_i))\pmod{p^2}.
\]
For $i>c$ the factor at $h=p$ changes from $p$ to $p(2u+1)$. The other unit factors are needed only modulo $p$, so the ratio is $(2u+1)B_i\bmod p^2$.
At $i=c$ use $B_c=(-1)^c\prod_{h=1}^c(1-p/h)$. Relative to $W_{a-1}(u)$ the product of the integral ratios is
\[
 (1-2paH_c)(1-2pH_c)(1-2p(a-1)H_c)\equiv1-4paH_c .
\]
For $i>c$ the pair $i,p-1-i$ contributes $(2u+1+2v+1)B_iB_{p-1-i}=2a B_i B_{p-1-i}$ modulo $p^2$.
Squaring $\sum B_i z^i=(1-4z)^{-1/2}$ gives the total multiplier
\[
 1-4paH_c+a(4^{p-1}-B_c^2)
 \equiv1+2pa(q_p-H_c)\pmod{p^2}.
\]
Finally $2q_p=\sum_{j=1}^{p-1}\binom pj/p\equiv\sum_{j=1}^{p-1}(-1)^{j-1}/j
 =H_{p-1}-H_c\bmod p$. The multiplier is $1+6pa q_p\equiv64^{(p-1)a}$.
\end{proof}

\section{The two short solutions}\label{seven12}
Let $x=pa$ and write $Q(k)=2(2k+1)(5k(k+1)+2)$ as in the Domb recurrence.
Take $u_0=1,v_0=0$ and $u_1=Q(x)/(x+1)^3,v_1=-64/(x+1)^3$.
For $d=u,v$ and $2\le i<p$, with $k=x+i$, put
\[
 k^3d_i=Q(k-1)d_{i-1}-64(k-1)^3d_{i-2},\qquad
 L_i=\prod_{j=1}^i\frac{-(2x+2j-1)^2}{64(x+j)^2}.
\]
Use the same product for $i=0,1$. By induction
$D_{x+i}=u_i D_x+x^3v_i D_{x-1}$ and $t_{x+i}=t_xL_i$.
Define
\[
 (X(a),V(a))=M^{(1-p)a}\sum_{i=0}^{p-1}P(x+i)L_i(u_i,v_i),\qquad
 R(a)=-64^{(p-1)a}V(a).
\]
Thus, with $\Delta_p(a)=S(p(a+1))-S(pa)$, we have the exact identity
\begin{equation}\label{twoinput}
 \frac{\Delta_p(a)}{t_a}=X(a)F(a)+p^3a^3 V(a)(B_{pa}/B_a)^2 D_{pa-1}.
\end{equation}
\section{Extension of the two entries to the small primes}\label{analytic16}
We first show for every odd prime that
\begin{equation}\label{twocol}
 B(a):=\Delta_p(a)/t_a-p^2 P(a)D_a
       =C_0(a)D_a+L_0(a)a^3D_{a-1}
\end{equation}
where each series coefficient of degree $j$ has valuation at least
\[
 b(j)=
 \begin{cases}
 \lceil j/6\rceil-1,&p=3,\\
 \lceil (1-3/p-1/(2(p-1)))j\rceil,&p\ge5 .
 \end{cases}
\]
The notation $B(a)$ here denotes the block difference, distinct from the central coefficient $B_a$.

\subsection*{The analytic estimates}
Repeat the construction in Lemmas~\ref{fac}--\ref{analytic} with a linear weight estimate. For $p\ge5$ the summed logarithms have valuation at least $(1-3/p)(s+1)$ at degree bound $s+1$. Every factor used in exponentiating has bound at least two. At total bound $j$ the cost of the factorial is at most $j/(2(p-1))$. The unit powers have valuation at least $j-v_p(j!)$ at binomial index $j$, enough also after expanding the falling factorial. Products add weights, and affine integral substitutions do not raise degrees.

At three the summed logarithm corresponding to $s$ has valuation at least
\[
 s-v_3(s)-\lfloor\log_3(s+1)\rfloor+
 {\bf1}_{s\ \mathrm{odd}}\ \ge\ (s+1)/6+1/2 .
\]
The extra unit of valuation comes from summing inverse powers of $1,2$ modulo three. For $s=1,\ldots,7$ the lower bounds on the left are $2,1,2,3,5,4,7$. For $s\ge8$ both losses are at most $(s+1)/3$, giving $(s-2)/3$ as required. Exponentiating a product of $r$ terms costs at most $r/2$ and thus leaves valuation at least $j/6$ at total bound $j$. Unit powers have valuation at least $j/2$. The short products in Lemma~\ref{block} use only unit denominators. Reduction to moments can cost one digit at three in $M_2$. It costs this only once since the higher moments are linear combinations of lower moments with integral multipliers. The subsequent polynomial divisions in Lemma~\ref{analytic} are by monic linear factors and powers of $64$. These facts give $b(j)$, including the subtraction in \eqref{twocol}, since the subtracted polynomial has degree two and contains $p^2$.

For clarity, the vanishing of the shifted tail in Lemma~\ref{analytic} requires two checks at small primes. The summed logarithm $g$ is still odd, with coefficients in $p\Zp$ by the preceding estimates. The factor $uv(u+v)$ in the odd differences and the factor $p^{2d}(u+v)$ in the odd sums in Lemma~\ref{cubic} therefore still give $D_{pa}-D_a\in pa^3\Zp$ after inclusion of the ordinary binomial square. This suffices for the analytic error $O(u^3)$. At five the determinant $-12$ is a unit. At three first multiply \eqref{tail} by three to make the coefficients integral. By Lemma~\ref{neigh}, $D_{3a}\equiv D_a$ and $D_{3a-1}\equiv D_{a-1}$ modulo nine, since $64\equiv1\bmod9$ and $B_{3a}/B_a\equiv1\bmod9$. Thus the two rows still have determinant $-12$ modulo nine, of valuation exactly one. Their inverses are uniformly bounded. The limiting argument forces every $3c_i$ to vanish, hence also $c_i=0$. This proves \eqref{twocol} without the pivot of Theorem~\ref{trans}.

The same reasoning applies separately to $D_{pa}$ and
$(pa)^3D_{pa-1}$. In the latter case the shifted argument at
$a=j+u$ uses $D_{pu+(pj-1)}$ for $j>0$, and at $j=0$ the
whole expression is $O(u^3)$. Write the resulting rows as
\[
 D_{pa}=c(a)D_a+a^3 l(a)D_{a-1},\qquad
 (pa)^3D_{pa-1}=d(a)D_a+a^3 e(a)D_{a-1}.
\]
For $p=3$ the one possible moment denominator occurs only
at weight at least two and is absorbed by the coefficient
valuation. In particular all four series are integral.
To see this directly, every nonconstant summand in a complete
ratio has valuation at least one, and every application of the
moment calculation to the other indices already carries $p^2$.
The advance from $pa$ to $pa+p-1$ now has the form
$C(a)D_a+a^3 L(a)D_{a-1}$, with integral restricted $C,L$.
Writing $a=x-1$ and applying the backward recurrence gives
\[
 D_{px-1}=-\frac{x^3 L(x-1)}{64}D_x+
 \left(C(x-1)+\frac{Q(x-1)L(x-1)}{64}\right)D_{x-1}.
\]
This proves the two-row construction at three and five without
using scalar division.
\section{Coefficient estimates and transfer at three}\label{sec3new}
We use $\Lambda=\mathbb Z_3[X]_{\le4}$. All coefficientwise estimates
below concern restricted series over $\mathbb Z_3$.

\emph{Step 1. A sharper bound for complete ratios.}
In the logarithm of a complete factorial ratio, sum the term of
degree $s$ as in Lemma~\ref{fac}, giving degree bound $j=s+1$.
Each summed term, \emph{after taking the difference} at $u+v,u,v$,
has coefficient valuation at least $(j+1)/2$.
Indeed, the bound before this difference is
\[
 s-v_3(s)-\lfloor\log_3(s+1)\rfloor+{\bf1}_{s\ {\rm odd}} .
\]
It suffices at $s=1$ and $4\le s\le11$ by substitution. For
$s\ge12$ use $2\log_3(s+1)\le s/2-1$, true at twelve and thereafter by
differentiation. At $s=3$ summing the cubes costs nothing since the
sum is $u^2(u-1)^2/4$. At $s=2$ the sum of the squares is
$(2u^3-3u^2+u)/6$. Its difference at $u+v,u,v$ is $uv(u+v-1)$,
and the multiplier contains $3^2$. This proves the assertion,
also after integral linear substitutions such as those used in $V_i$.

In an exponential, $r\ge1$ factors of total degree bound $j$ therefore
cost at most $(r-1)/2$ from the factorial and leave valuation at
least $(j+1)/2$. In particular the complete ratios are one modulo nine
coefficientwise. The short factors have valuation at least $j$ at
positive degree $j$, and the unit powers at least $(j+1)/2$ by the
factorial bound. Products preserve the latter estimate for positive
indices. In the moment expansion one division by three may occur
in $M_2$, and the recursion for higher moments never multiplies two
moments. At weight bounds zero and one there is no such loss.
Consequently both coefficient series of \eqref{twocol} have valuation
at least $\lfloor j/2\rfloor$ at degree $j$. Indeed for $j\ge2$,
$\lceil(j+1)/2\rceil-1=\lfloor j/2\rfloor$. The factors $3^2a^2$
and $3^3a^3$ covering index shifts pay their own weights. The tail
elimination in Lemma~\ref{analytic} preserves these bounds by the
argument at three in Section~\ref{analytic16}.

\emph{Step 2. Integral endpoint elimination.}
For each weight $z\in\mathbb Z_3[X]_{\le4}$ the same estimates
apply to its block. Indeed substitution of $3a+i$ in $z$ gives
a factor $3^j$ at degree $j$, and its multiplication preserves
the bounds before moment reduction. There is no extra division
in eliminating shifted terms. Thus both entries are integral and
restricted. The endpoint elimination of Section~\ref{dred} works
unchanged since its determinant $5/2$ is a unit at three.
It gives $F$ and the exact transfer
\[
 S_z(3n)=S_{zF}(n)+t_n(n^5Y_z(n)D_n+n^3 R_z(n)D_{n-1})
\]
with integral restricted $Y_z,R_z$. We need no scalar estimate
at three from this elimination. The normalized digits will follow
from Section~\ref{compact16}.
\section{Reflection and the exact pairing}\label{ortho}
The functional equation of the Domb recurrence controls the initial data of a differential system. This gives a way to study the orbit over $\mathbb Q_p$ without inferring its exact dimension from modular approximations. The first subsection, including
reflection and the determinant of $U$, applies to every odd prime.
At three and five use Section~\ref{analytic16}. The scalar
quotient and pairing at $w_0=-1/256$ will be used only at three
and at primes at least seven. The divisibility assertion in
Theorem~\ref{pairing10} concerns $p\ge7$.

\subsection{The two Domb entries}
Write $v(a)=(D_a,D_{a-1})^{\mathsf t}$. There is a matrix of restricted series
\begin{equation}\label{U10}
 v(pa)=U(a)v(a),\qquad U(a)=
 \begin{pmatrix}c(a)&a^3l(a)\\a^3f(a)&g(a)\end{pmatrix}
 \quad (a\ge1).
\end{equation}
For the first row use the expansion of $D_{pa}$ in Lemma~\ref{block} and the tail argument of Lemma~\ref{analytic}, taking the single term at digit zero and removing the complete central ratio. The latter is an analytic unit. In particular $c(0)=1$. For the second row start with the first row at $a-1$. From $p(a-1)$ advance $p-1$ steps, retaining both starting entries. The coefficient of $D_{p(a-1)-1}$ contains $p^3(a-1)^3$. More explicitly, to know that starting entry one can instead expand $(p(a-1))^3D_{p(a-1)-1}$ directly by the $V_i$ calculation in Lemma~\ref{block}. Its shifted constants vanish by the same argument, since at a positive offset $j$ the germ in \eqref{tail} uses $D_{pu+pj-1}$ with nonnegative offset $pj-1$, and at offset zero the whole expression is $O(u^3)$. Thus $D_{pa-1}$ has a restricted expression in $D_{a-1},(a-1)^3D_{a-2}$. Substitute
\[
 64(a-1)^3D_{a-2}=Q(a-1)D_{a-1}-a^3D_a.
\]
This proves the asserted form, also at $a=1$. Moreover $g(0)\equiv1\bmod p$, by putting $a=p^k$ and applying digit factorization.

A restricted row $r$ annihilating $v(a)$ for every positive integer is zero. Divide by the lowest power of $a$ common to its entries, if the row is nonzero. At $a=p^k,2p^k$ the two columns form a matrix of determinant $-12$ up to sign modulo $p$ (modulo nine at three), whereas the two rows of coefficients converge to the same nonzero row. Uniform boundedness of the inverses gives a contradiction. Clearing denominators first allows this argument also for meromorphic rows given by fractions of restricted series.

Let
\[
 B(x)=\begin{pmatrix}Q(x)/(x+1)^3&-64x^3/(x+1)^3\\1&0\end{pmatrix},
 \quad B^{[p]}(x)=B(px+p-1)\cdots B(px).
\]
By uniqueness,
\[
 U(x+1)B(x)=B^{[p]}(x)U(x).
\]
Taking determinants, the factors $x^3/(x+1)^3$ cancel by telescoping. Hence $\det U(x+1)=64^{p-1}\det U(x)$, and evaluation at nonnegative integers gives
$\det U(x)=g(0)64^{(p-1)x}$.

For $S_0=\left(\begin{smallmatrix}0&64\\1&0\end{smallmatrix}\right)$ put
\[
 U^\vee(x)=64^{(p-1)x}S_0 U(-x)S_0^{-1}.
\]
It satisfies the same intertwining relation. Indeed
$B(x)=64 S_0 B(-x-1)^{-1}S_0^{-1}$ by $Q(-x-1)=-Q(x)$. Multiplying this equation for $p$ successive arguments gives the analogous relation with $64^p$ and $B^{[p]}$. Substitution proves the assertion. Now $U^\vee(0)v(0)=g(0)v(0)$. The intertwining relation is regular at all nonnegative integers, so induction gives $U^\vee(a)v(a)=g(0)v(pa)$.

Uniqueness gives $U^\vee=g(0)U$. The bottom right entry at zero gives $1=g(0)^2$, so $g(0)=1$. In particular $g(x)=64^{(p-1)x}c(-x)$. The determinant and the factors $x^3$ in the two other entries now give
\[
 c(x)c(-x)\equiv1\pmod{x^6}.
\]
Let $b(x)$ denote the complete ratio $B_{px}/B_x$ from Lemma~\ref{fac}, distinguished from the step matrix by the lower-case letter. Its logarithm is odd by Lemma~\ref{cubic}. Consequently
\begin{equation}\label{pairinit}
 d_*(x)=b(x)^2 c(x),\qquad d_*(0)=1,\qquad
 d_*(x)d_*(-x)\equiv1\pmod{x^6}.
\end{equation}
This is the only initial-series identity needed below.

\subsection{A variable base and a scalar quotient}
Write $w_0=-1/256$, $H_w(X)=4w(2X+1)^2$ and
\begin{align*}
 K_w Z={}&X^5 Z(X)-H_w(X)Q(X)Z(X+1)\\
 &+64H_w(X)(X+1)H_w(X+1)Z(X+2),\\
 d(w)={}&(1-64w)(1-256w).
\end{align*}
The coefficient of $X^{j+5}$ in $K_w X^j$ is $d(w)$. Whenever this is a unit the quotient by the image of $K_w$ has basis $1,X,\ldots,X^4$. Indeed descending division on polynomials has integral coefficients, so both quotient and remainder maps extend by continuity. Their identities on polynomials extend too, including uniqueness by applying the maps to $K_w Z$.

The scalar quotient coincides with the two-entry reduction of Section~\ref{dred}. In the pair of coefficients $(C,L)$ on $D_a,a^3D_{a-1}$ eliminate $L$ by using $R_1=-L$, $Y_1=0$. The resulting scalar is
\[
 C(X)+H_w(X)(X+1)L(X+1).
\]
For an endpoint difference with general $Y_1,R_1$ this operation gives $-K_wY_1$. Conversely every term in the image of $K_w$ is realized by an endpoint difference by choosing $R_1=-64H_wY_1(X+1)$. Denote the scalar remainder by $\pi_w(C,L)$.

Take first the two bases $w$ upstairs and $u=w^p$ downstairs. For a weight $z$ use the expression
\begin{equation}\label{opensum}
 \sum_{i=0}^{p-1} w^i z(pa+i)
       \left(\frac{B_{pa+i}}{B_a}\right)^2D_{pa+i}
   =C(a)D_a+L(a)a^3D_{a-1}.
\end{equation}
The construction of \eqref{U10} and the short recurrence give this pair over the restricted series ring, including for restricted $z$. Define $\mathcal T_w z=\pi_u(C,L)$ with these coefficients. It descends from the quotient at $w$. In fact a difference of upstairs endpoints telescopes across the $p$ terms. An upstairs endpoint divided by $B_a^2 u^a$ at index $pa$ has the form
\[
 b(a)^2\big((pa)^5 Y_1(pa)D_{pa}+(pa)^3R_1(pa)D_{pa-1}\big).
\]
By \eqref{U10} its coefficient on $D_a$ is divisible by $a^5$ and that on $D_{a-1}$ by $a^3$. Therefore it is a downstairs endpoint, proving descent. These identities can also be checked after multiplying by the common base power, so no inverse of $w$ is required.

\subsection{The differential system}
Put $\partial=w\,d/dw$ and write $K_w 1=\sum_{i=0}^5\lambda_i(w)X^i$. Thus $\lambda_5=d$. Let $A(w)$ have entries $1$ on the upper adjacent diagonal in the first four rows, final row $(-\lambda_i/d)_{0\le i<5}$ and all other entries zero. Write $T(w)$ for the matrix with rows $\mathcal T_w(X^i)$ in ascending powers. Then
\begin{equation}\label{connection}
 \partial T=A(w)T-pT A(w^p).
\end{equation}
Indeed $\partial+X$ on the source quotient is well-defined because it commutes with $K_w$. A shift by $j$ in the weight is compensated by differentiating $w^j$. The identical argument gives $\partial+pX$ on the target. For a pair at the target the term $u(X+1)L(X+1)$, including the factor $4(2X+1)^2$, has exactly this same compensation. Differentiating $w^i$ in \eqref{opensum} adds $i$, so the transfer intertwines the two operations. Their actions on polynomial rows are respectively $\partial+A(w)$ and $\partial+pA(w^p)$, with matrix action on the right. This gives \eqref{connection}.

All entries belong to the $p$-adic completion of
$\Zp[w,1/d(w),1/d(w^p)]$. Indeed the reduction of a polynomial uses only those denominators and the tails tend uniformly to zero by integrality of division. Evaluation at zero by Taylor expansion is injective on the completion. Modulo $p^m$ a rational polynomial in the localization has denominator with constant coefficient one, so a zero series implies zero numerator. Apply this for every $m$. Thus identities established by formal expansions at zero hold at the regular points used below.

The operator $\mathcal L=\sum_{i=0}^5\lambda_i\partial^i$ is formally skew adjoint for $\partial^\dagger=-\partial$. In fact the coefficient polynomial at $w^j$, $j=0,1,2$, changes sign under $X\mapsto-X-j$. This follows from oddness of $X^5$, the identity $Q(-1-X)=-Q(X)$ and the exchange of the two squared factors in the $w^2$ term. The shift by $j$ is forced by moving $w^j$ across the derivative.

Define $G(w)$ as the symmetric part of the matrix of the following bilinear expression in the jets of $f,g$ through order four:
\[
 \mathcal B(f,g)=\sum_{k=1}^5\sum_{j=0}^{k-1}
 (-1)^j\partial^j(\lambda_k f)\,\partial^{k-1-j}g .
\]
Differentiating cancels successive terms, giving
$\partial\mathcal B=f\mathcal Lg-g\mathcal L^\dagger f=f\mathcal Lg+g\mathcal Lf$.
Replace both derivatives of order five using the equation $\mathcal L=0$. The lower jets are independent indeterminates and hence
\[
 \partial G=-A^{\mathsf t}G-GA,\qquad
 G_{ij}=0\quad(i+j>4),\qquad G_{i,4-i}=(-1)^i d .
\]
The last entries come solely from the fifth derivative. In particular $\det G=d^5$, and $G(0)$ is exactly the signed anti-diagonal matrix.

By \eqref{connection}, $T^{\mathsf t}G(w)T$ and $p^4G(w^p)$ satisfy the same equation
$\partial Z=-p(A(w^p)^{\mathsf t} Z+ZA(w^p))$.
At $w=0$, only digit zero contributes to \eqref{opensum}, $K_0Z=X^5Z$, and the second entry disappears in scalar reduction.

Thus $T(0)_{ij}=p^i[X^{j-i}]d_*(X)$. The initial entry of $T^{\mathsf t}GT$ at $i,j$ is
\[
 (-1)^i p^4[X^{i+j-4}]d_*(X)d_*(-X)
\]
with coefficients of negative index taken as zero. By \eqref{pairinit} these are the entries of $p^4G(0)$. Solutions with this initial value are unique over $\mathbb Q_p[[w]]$. At order $m>0$ the operator on the unknown coefficient is $m$ times the identity plus a nilpotent, since left and right multiplication by the nilpotent constant companion and its transpose commute. We have proved
\begin{equation}\label{openpair}
 T(w)^{\mathsf t}G(w)T(w)=p^4G(w^p).
\end{equation}
Taking determinants and choosing the sign at zero gives
\begin{equation}\label{signdet}
 \det T(w)=p^{10} d(w)^{5(p-1)/2}
     \left(\frac{d(w^p)}{d(w)^p}\right)^{5/2}.
\end{equation}
The last power is the binomial branch at one, convergent in the completion since the fraction is one modulo $p$. Its square is the required fifth power. The positive sign follows from the triangular matrix $T(0)$.

\subsection{Closing the base}
For regular units $u,v$ with $u/v\in1+p\Zp$, let $P(u,v)$ be the matrix on quotients induced by multiplication by $(u/v)^X$. It is well-defined since
\[
 (u/v)^X K_u Z=K_v((u/v)^X Z).
\]
It is invertible with inverse $P(v,u)$. Varying $u$ in the residue disc of $v$ gives
$u\partial_u P=A(u)P$ and $P(v,v)=1$, by differentiation of the multiplier and reduction of $X^5$. This is legitimate because $\exp(X\log(u/v))$ converges in the restricted ring and so does the differentiated series.

It follows that $P(u,v)^{\mathsf t}G(u)P(u,v)=G(v)$ by differentiation and the initial value. The determinant of $P(u,v)$ is the branch of $(d(v)/d(u))^{5/2}$ congruent to one, since the multiplier is one modulo $p$.

At $w=w_0$, the closed matrix $F=T(w_0)P(w_0^p,w_0)$ represents $A_p$ on rows. Indeed this last multiplication inserts the factor $(w_0^{p-1})^a$ required in the normalized block, and scalar elimination commutes with it after changing the base. The exact pair is unique by the argument for \eqref{U10}; the scalar quotient and the endpoint reduction agree. Equations \eqref{openpair}--\eqref{signdet} give
\[
 F^{\mathsf t}G(w_0)F=p^4G(w_0),\qquad
 \det F/p^{10}\equiv d(w_0)^{5(p-1)/2}\pmod p.
\]
The first equation makes the normalized determinant a sign. Since $d(w_0)=5/2$, this sign is $\chi=(\frac{10}{p})$. For rows put $[r,s]=rG(w_0)^{-1}s^{\mathsf t}$. Its Gram matrix is zero for $i+j<4$ and has entries $(-1)^i/d(w_0)$ on the anti-diagonal by reversing the triangular system. Thus $[P,P]=40^2/(5/2)=640$.

\begin{proof}[Conclusion of Theorem~\ref{pairing10}]\phantomsection\label{pfpairing10}
We have just proved the pairing formula and determinant. For $U_0=p^{-2}F$ the inverse is conjugate to the transpose, so the multiset of roots is closed under inversion over an algebraic closure. The roots outside $\{1,-1\}$ occur in pairs of product one. In odd dimension the sign $\chi$ occurs with odd multiplicity.

Solving over $\mathbb Q_p$ and scaling yields a primitive integral row $z$ with $zF=\chi p^2z$. Section~\ref{dred} gives the asserted exact divisibility for every length. Its endpoint is divisible by $p^3$ with the specified reduction after division. This completes Theorem~\ref{pairing10}.
\end{proof}
\section{Unreduced pairs and the prime five}\label{pffive14}
Let $p\ge5$, $\mathcal B=\Zp\langle X\rangle^2$. For $x=(A,L)$ write
\[
 S_x(n)=\sum_{0\le k<n}t_k(A(k)D_k+L(k)k^3D_{k-1}).
\]
The notation agrees with the original one on identifying $z$ with
$(z,0)$. The block expansion before endpoint elimination gives a
linear map $T$ of $\mathcal B$ into itself with
\begin{equation}\label{unred14}
 S_{Tx}(n)=S_x(pn),\qquad
 Tx\equiv (u_0+u_1 X+u_2 X^2,0)\pmod{p^3},
 \qquad u_i\in p^i\Zp .
\end{equation}
We verify the coefficientwise assertion. The integral matrix
\eqref{U10} exists also at five by the estimates at that prime in Section~\ref{analytic16}. Indeed its first row uses the zero digit,
and the second uses the advance from $p(a-1)$ with the expansion of
$(p(a-1))^3D_{p(a-1)-1}$ followed by the backwards recurrence with
denominator $64$. No scalar quotient is used. Its first row satisfies
$c\equiv1,\ l\equiv0\bmod p^3$. For this, the summed logarithms in
Lemma~\ref{fac} have every coefficient in $p^3\Zp$.
For $p\ge7$ this was shown in Lemma~\ref{cubic}. At $p=5$ for $s=1,2$
use respectively the divisibility of the sums of inverse
powers by $5^2,5$, as in that lemma. For $s=3,4,5$ the bound
$s-v_5(s)-\lfloor\log_5(s+1)\rfloor$ is at least three, and for
$s\ge6$ the lower bound $(1-3/5)(s+1)$ rounds up to at least three.
Thus the complete ratios are one modulo $p^3$ in coefficient norm.
For nonzero digit $i$ in the expression for $D_{pa}$ in
Lemma~\ref{block}, the factor $p^2a^2$ gains another $p$ from
a central ratio in $V_i$ if $i\ne(p-1)/2$. One of the two complementary
digits then exceeds $(p-1)/2$. At $i=(p-1)/2$ the missing factor is
supplied by $2k-1$ with $k=pa-pu-i$. Moment reduction and removal of
the shifted tail are integral. This proves the first-row claim.

In the short block the weight $L(pa+i)(pa+i)^3$ multiplies
$D_{pa+i-1}$. At $i=0$ it already contains $(pa)^3$, and for $i>0$
the usual advance applies. Every digit in both weights consequently
has its coefficient on $D_{pa-1}$ divisible by $(pa)^3$ before
\eqref{U10}. The remaining short factors are series in $pa$, up to
the complete central ratio and $w_0^{(p-1)a}$. The latter has coefficient
valuation at least $j-v_p(j!)$ at binomial index $j$ after expansion,
at least three for $j\ge3$. This proves \eqref{unred14}.

\section{The unit direction and two residual directions at five}\label{fiveL15}
Write $\mathcal B=\mathbb Z_5\langle X\rangle^2$ and use $T$ from
\eqref{unred14}. Here $e=(1,0)$, $Y=(0,1)$, and $X^i$ in a pair
calculation denotes $(X^i,0)$. Let $\ell(z)=S_z(1)$, the constant
coefficient of the first component. Thus
$\ell(T^r z)=S_z(5^r)$. The valuation on a pair is the minimum
valuation of all its coefficients.

\emph{Step 1. Removing the unit direction.}
The reduction of $T$ modulo five has image in the line spanned by
$e$, and $Te\equiv3e\bmod5$. Therefore
$\ell(T^r e)\equiv3^r\bmod5$. For each integral $z$ set
\[
 b_r(z)=\frac{\ell(T^rz)}{\ell(T^re)},\qquad
 z_r=T^rz-b_r(z)T^re.
\]
We claim $z_r\in5^r\mathcal B$. This holds at $r=0$. If true at
$r$, $Tz_r$ is constant in the first component and zero in the
second modulo $5^{r+1}$. Subtracting the multiple
$(b_{r+1}(z)-b_r(z))T^{r+1}e$ kills that constant. The multiple has
coefficient divisible by $5^r$ and hence leaves zero in both components
modulo $5^{r+1}$. This proves the claim and the convergence of $b_r(z)$.
Put $\psi(z)=\lim_r b_r(z)$ and $\lambda=\psi(Te)$. We have
\[
 \psi(e)=1,\quad \lambda\equiv3\bmod5,\quad
 \psi(Tz)=\lambda\psi(z),\quad
 \psi(z)\equiv\ell(Tz)/3\bmod5.
\]
Indeed $b_r(Tz)=b_{r+1}(z)b_r(Te)$, and the last assertion follows
from reduction of $Tz$ modulo five. The functional $\psi$ is
integral and continuous. Its kernel is stable under $T$.
Let $qz=z-\psi(z)e$ be the projection onto this kernel.

\emph{Step 2. A short calculation to four digits.}
We record the coefficients needed for the change of lattice. Write
$x=5a$ and let $u_i,v_i,L_i$ be the short block entries of
Section~\ref{seven12}. For $z=(A,L)$ put
\begin{align*}
 U_z(a)&=M^{-4a}\left(A(x)+
 \sum_{i=1}^4 L_i\left(A(x+i)u_i+L(x+i)(x+i)^3u_{i-1}\right)\right),\\
 V_z(a)&=M^{-4a}\left(L(x)+
 \sum_{i=1}^4 L_i\left(A(x+i)v_i+L(x+i)(x+i)^3v_{i-1}\right)\right).
\end{align*}
These are the coefficients before the complete central ratio and
before replacing $D_{5a},D_{5a-1}$ by the two entries at $a$.
The second coefficient is used with $(5a)^3D_{5a-1}$.
The terms above come from the advance by $i$ for the first part and
by $i-1$ for the second. Both series have coefficients divisible by
$5^j$ at degrees $j=1,2,3$, and by $625$ at degrees $j\ge4$.
For the rational factors and shifted input series this follows by
expansion in $5a$, and for $M^{-4a}$ it follows from
$j-v_5(j!)\ge4$ for $j\ge4$.

For every $z$ the first three coefficients of $U_z$ give the first
component of $Tz$ modulo $125$, and the second component vanishes
at this precision by the proof of \eqref{unred14}. Moreover,
\begin{equation}\label{shortfive15}
  z\in\ker\psi\quad\Longrightarrow\quad
  Tz\equiv (U_z(a),125 V_z(0))\pmod{625}
\end{equation}
coefficientwise, using $a$ as the output variable.
In fact $U_z(0)=\ell(Tz)\equiv 0\bmod5$ on the kernel, so
$U_z$ has all coefficients divisible by five. The complete central
ratio is one modulo $125$ and the top row of \eqref{U10} is $(1,0)$
modulo $125$. The second row is $(0,1)$ modulo five. To see the
latter, advance four places from $5(a-1)$. The coefficient on
$D_{5(a-1)}$ is $D_4\equiv1\bmod5$ and the other term has the
explicit factor $125(a-1)^3$. As in the construction of \eqref{U10},
the remaining expansion is integral, or equivalently one can reduce
the second row of $U(a+1)B(a)=B^{[5]}(a)U(a)$.
Take that row before reducing modulo five. Only the steps through
the fourth digit occur in it, so the denominator of the fifth
step never enters. The second row of $B^{[5]}(a)$ is $(D_4,0)$
modulo five. Since $D_4\equiv1$ and the first row of $U(a)$
is $(1,0)$ modulo five, multiplication by $B(a)^{-1}$ over
$\mathbb F_5(a)$ gives $(0,1)$.
Together these observations prove \eqref{shortfive15}.

Here are the short coefficients before the complete factors.
\[
\begin{array}{c|rrrrr}
 z &[a^0]U_z &[a^1]U_z &[a^2]U_z &[a^3]U_z &125V_z(0)\\\hline
 e   &68&480&375&500&0\\
 X   &120&50&375&500&500\\
 X^2 &451&455&275&250&250\\
 X^3 &438&160&225&0&375\\
 Y   &523&410&225&125&500
\end{array}\qquad(\bmod 625).
\]
For a direct recipe take $a=0,1,2,3$ in the formula above.
With $d_i$ denoting the $i$th forward difference at zero of these
four values of $U_z$, the first four entries are
$d_0,d_1-d_2/2+d_3/3,(d_2-d_3)/2,d_3/6$.
All denominators in this calculation are units. In particular
\[
 \psi(X^2),\psi(X^3),\psi(Y)\equiv2,1,1\bmod5,\qquad
 \psi(X)\equiv15\bmod25 .
\]
For the last entry use $TX\equiv120e\bmod25$ and
$\lambda\psi(X)=\psi(TX)$.

\emph{Step 3. A stable lattice.}
Inside $\ker\psi$ take the closed lattice $\mathcal M$ given in
coordinates by the following generators, with coefficients tending
to zero in each of the two infinite lists:
\[
  qX,\quad 5qX^2,\quad 5qX^3,\quad 5qY,\qquad
  25qX^i\ (i\ge4),\qquad 25q(X^iY)\ (i\ge1).
\]
These coordinates are unique since $q$ changes only the first
constant coefficient. In particular $25\ker\psi\subseteq\mathcal M$.
We claim $R=T/25$ preserves $\mathcal M$. For $z=qX$ use
\eqref{shortfive15} and the table. The coefficient on $a$ is divisible
by $25$, that on $a^2$ by $125$, and the cubic and second constant
are divisible by $125$. The other nonconstant entries beyond these
are divisible by $625$. For $z=5qX^2,5qX^3,5qY$, the coefficient on
$a$ in $Tz$ is divisible by $25$, that on $a^2$ by $125$, and the
cubic and second constant by $625$. Entries of degree at least four
in the first component and positive degree in the second are divisible
by $5^5$. For a generator $25qz$, $T(qz)$ has coefficient on $a$
divisible by five, quadratic divisible by $25$, and all other terms
besides the first constant divisible by $125$. In every case these
bounds give the required divisibilities after division by $25$.
The first constant is prescribed by membership in the kernel.

The first four coordinates of $R$ on the first four generators are
therefore given modulo five by the rows of
\[
 \begin{pmatrix}
   4&3&4&4\\
   4&1&0&0\\
   1&4&0&0\\
   1&4&0&0
 \end{pmatrix}.
\]
For example the top left entry is $(50-15\cdot480)/25\bmod5$.
In the last three rows the tail coordinates vanish modulo five.
Every tail generator maps to zero modulo $5\mathcal M$.
Allow an unspecified tail in the first row. Call the full first
and second reduced rows $h,k$, respectively. Since the third and
fourth rows are $4k$, the reduced image is exactly their plane, and
\[
 Rh=4h+(3+4\cdot4+4\cdot4)k=4h,\qquad Rk=4h+k
 \quad\bmod5 .
\]
The two eigenvectors $h,2h+k$ have eigenvalues $-1,1$, respectively.
Thus after one application the reduction is periodic with period
dividing two. The functional $f=\ell/5$ is integral on $\mathcal M$.
It vanishes on the tail modulo five and has values $-3,-2,-1,-1$
on the four generators. Consequently
\[
 f(h)\equiv4,\qquad f(k)\equiv1,\qquad f(2h+k)\equiv4\bmod5 .
\]
Both eigenvectors are visible at length one.

\emph{Step 4. Applying the lattice to the prescribed weight.}
Write $\gamma_5=\psi(P)$. Then $qP=26qX+40qX^2\in\mathcal M$.
If $\gamma_5=0$, we have $P=qP$ and
$S(5^r)=\ell(T^rP)=25^r\ell(R^rP)\in5^{2r}\mathbb Z_5$.
In particular $v_5(S(5^{r+1})-25S(5^r))\ge2r+2$. This is all
we use until the convergence argument in Section~\ref{fifth15}.

\emph{Step 5. Returning to the normalized law.}
For $x\in\mathcal M$, suppose $f(R^r x)\to0$ along a set of indices
containing infinitely many of each parity. Then $Rx\in5\mathcal M$.
Indeed the reduction of $Rx$ lies on the plane of Step 3. Evaluating
both parities makes the sum and the difference of its two
eigencomponents vanish after application of $f$. Both components
are zero because their two multipliers are units and $2$ is invertible.
Apply the same argument to $Rx/5$, subtracting one from the indices.
Induction gives $R^r x\in5^r\mathcal M$ for every $r$.
\section{The Domb period and the split surface}\label{secsurface15}
The construction of an algebraic surface for a different hypergeometric
period by He and Jian \cite{HeJian15} motivated the use of a quadratic
cover and the form $\Psi$. We give the Domb cover, the two rational
sheets and the polynomial reduction explicitly. No comparison theorem
for periods of that other family enters the calculation.

\subsection{Identifying the period}
Define the linear functional $\mathcal B$ on polynomials in $a,b,u,v$
by
\[
 \mathcal B(a^i b^j u^k v^\ell)=
 \frac{B_iB_jB_kB_\ell}{4^{i+j+k+\ell}} .
\]
For formal series in $z$ with polynomial coefficients use it coefficient
by coefficient. We claim that
\begin{equation}\label{period15}
 \mathcal B\big((f_z g_z)^{-1/2}\big)
       =\sum_{n\ge0} B_n^2D_n(-z/256)^n .
\end{equation}
The square root here has constant term one. Equivalently the period
uses the four beta weights of parameters $1/2,1/2$, each normalized
to have integral one. Indeed integrating $a^i$ against its normalized
weight gives $B_i/4^i$ by the beta recurrence.

For a direct proof put
\[
 \mathcal D=(1+x+y+\zeta)(1+x^{-1}+y^{-1}+\zeta^{-1}).
\]
In the constant term of $\mathcal D^n$ the two multinomial index
vectors must coincide. Group the first two indices with total $j$
and the last two with total $n-j$. The sum of squares of the two
binomial rows gives $B_j,B_{n-j}$, leaving $\binom nj^2$ and hence
$\CT\mathcal D^n=D_n$. Replacing $(x,y,\zeta)$ by $(rs,sT,Tr)$
preserves constant terms because the map of exponent lattices has
determinant two. With $R=r+r^{-1}$, $S=s+s^{-1}$, $L=T+T^{-1}$
the product becomes $4+RS+(R+S)L$.
Use two further independent variables $h,k$ and set
\[
 a=(2+R)/4,\quad b=(2-S)/4,\quad
 u=(2+h+h^{-1})/4,\quad v=(2+k+k^{-1})/4.
\]
Taking constant terms in $r,s,h,k$ on polynomials in these quantities
is precisely $\mathcal B$, including the minus sign in $b$ by
$s\mapsto-s$. Now
\[
 1+\frac{zuv}{16}\mathcal D=C+EL,\qquad
 C=(f_z+g_z)/2,\qquad E=(f_z-g_z)/4.
\]
For example at $L=2$ the expression $4+RS+2(R+S)$ equals
$(R+2)(S+2)=16a(1-b)$, and at $L=-2$ it is $16b(1-a)$.
Expanding in $E/C$ gives
\[
 \CT_T (C+EL)^{-1}
 =C^{-1}\sum_{j\ge0}B_j(E/C)^{2j}
 =(C^2-4E^2)^{-1/2}=(f_zg_z)^{-1/2}.
\]
On the other hand expansion before taking any constant term gives
the right hand side of \eqref{period15}, since
$\CT (uv)^n=B_n^2/16^n$. This identifies the parameter and shows
that $P(\theta)$ inserts precisely the prescribed polynomial weight.
No analytic evaluation of the series at its boundary is required.

\subsection{The two sheets and the numerator}
\begin{proof}[Proof of Theorem~\ref{surface15}]\phantomsection\label{pfsurface15}
Put $H=(1-a)(1-b)uv$, $X_1=au-1$, $X_2=bv-1$, $X_3=Y-H$.
On $X_1=X_2=0$ one has
\[
 (u,v)=(1/a,1/b),\qquad f_z=1+z(1-b)/b,\quad g_z=1+z(1-a)/a.
\]
At $z=1$ this gives $f_1=v,g_1=u$ and $Q=H^2$. Thus the two
sheets have $Y=\pm(1-a)(1-b)/(ab)$.
To extend the equality into a polynomial identity define
\begin{align*}
 c(\sigma,\tau)&=H-(1-a+\sigma)(1-b+\tau)
       \bigl(v-\tau+\sigma(1-b)v\bigr)
       \bigl(u-\sigma+\tau(1-a)u\bigr),\\
 A&=\frac{c(X_1,X_2)-c(0,X_2)}{X_1},\qquad
 B=\frac{c(0,X_2)}{X_2}.
\end{align*}
These are polynomial divided differences since $c(0,0)=0$.
The first two factors after the minus sign at $(X_1,X_2)$ equal
$a(u-1)$ and $b(v-1)$, and the other factors equal $f_1,g_1$.
Consequently $Hc(X_1,X_2)=H^2-Q$. With
$Z=(HA,HB,Y+H)$ this proves
\[
 X\cdot Z=H(X_1 A+X_2 B)+(Y-H)(Y+H)=F .
\]

Let $J(U,V)$ denote the determinant of the four gradients of
$X_1,X_2,U,V$ in this order, in coordinates $a,b,u,v$. Define
\[
 N=H J(HA,HB)+2HA J(HB,H)-2HB J(HA,H).
\]
The coefficient of $\omega\wedge dY$ in the numerator of $\Psi$ is
$N+YJ(HA,HB)$. In fact $dX_3=dY-dH$ and $dZ_3=dY+dH$.
For a base differential $dU$ the product
$(dY-dH)\wedge dU\wedge(dY+dH)$ equals
$2\,dU\wedge dH\wedge dY$, producing the two factors of two.
The term with $Z_3$ contributes $(Y+H)J(HA,HB)$.
The signed average in $Y$ retains the even part of this coefficient.
Let $\mathcal A$ denote the ordinary average on polynomial coefficients
over the other three commuting involutions. The coordinate determinants
are already accounted for in the signed average of forms, giving
\begin{equation}\label{averaged15}
 \mathcal A_-\Psi(X,Z)=(\mathcal A N)\frac{\omega\wedge dY}{F^3}.
\end{equation}

\emph{A polynomial certificate.}
In this calculation write $Q^{[j]}=(d/dz)^jQ_z|_{z=1}$, so for
$f_*=a(1-b)uv$, $g_*=b(1-a)uv$ we have
\[
 Q^{[1]}=M_*(f_*+g_*+2f_*g_*),\qquad Q^{[2]}=2M_*f_*g_* .
\]
Set
\[
 W=5Q^2-33Q^{[1]}Q-20Q^{[2]}Q+30(Q^{[1]})^2,\qquad
 \mathcal E_i(U)=2Q\,\partial_i U-3(\partial_i Q) U
\]
for $i=a,b,u,v$. The key rational polynomial identity is
\begin{equation}\label{primitive15}
 W=\mathcal A\bigl(18N+\mathcal E_a(U_a)+\mathcal E_u(U_u)\bigr).
\end{equation}
We specify both a certificate for this finite step and a method of
recovering it. The columns in \path{Surface/primitive.tsv}
are $d,i,j,k,\ell,m$. Put $L_*=147456=2^{14}3^2$ and
$T_{ijk\ell}=(2a-1)^i(2b-1)^j u^k v^\ell$. Start both polynomials
at zero. Add $m T_{ijk\ell}/(2L_*)$ to $U_a$ when $d=0$ and
$m T_{ijk\ell}/L_*$ to $U_u$ when $d=2$.
The complete list of $366$ terms appears in Section~\ref{appsurface15}. To check the certificate expand the
two exact derivatives in \eqref{primitive15} and add $18N$.
Add the image under the transposition of $a,b$ to this polynomial,
then add the image of the resulting sum under the transposition of
$u,v$, and finally add the image of that new sum under the simultaneous
reflections of $a,b$. Subtract $8W$. Every coefficient is zero over
$\mathbb Q$. The program \texttt{Surface/surface.py} performs these
operations. As intermediate checks, $Q,W,N$ have $75,647,314$ nonzero
monomials respectively in the original four coordinates.

Here is a second way to specify the finite calculation without the
coefficient list. Use centered coordinates $\alpha=2a-1,\beta=2b-1,u,v$.
Enumerate $(d,i,j,k,\ell)$ lexicographically with $d=0,2$, exponents
from zero to five and an extra exponent six permitted in position
$d$ (positions start at zero). For $d=0$ retain $i+j$ odd and
$k\le\ell$, and for $d=2$ retain $i+j$ even and $i\le j$.
Form the $945$ columns
\[
       2Q\partial_d T_{ijk\ell}-3(\partial_d Q)T_{ijk\ell}
\]
in centered coordinates and append first $N$ then $W$.
To perform the average, discard monomials with $i+j$ odd and
sum coefficients over the orbits obtained by sorting the first two
and the last two indices separately. This works because averaging
distributes each orbit sum uniformly. Multiply by $2^{16}$ to clear
denominators. Take the pivot columns from left to right over
$\mathbb F_{1000003}$. There are $729$, the last of them $N$.
Keeping these columns and the target $W$, solve again over $\mathbb Q$.
The system is consistent with final coefficient $18$. The other
nonzero coefficients multiplied by $L_*$ give the listed integers,
since $\partial_\alpha=\partial_a/2$. In particular the modular
elimination is only a choice of columns. The identity in characteristic
zero is checked separately.

\emph{Passage to forms.}
In the top differential forms on $F\ne0$ a partial derivative of
a coefficient, multiplied by $\omega\wedge dY$, is exact by exterior
differentiation of the form omitting the corresponding coordinate,
with its alternating sign. Write $\sim$ for equality modulo such
derivatives, suppressing the volume form. For $k\ge1$ one has
\[
 \partial_Y(Y/F^k)=(1-2k)/F^k-2kQ/F^{k+1}.
\]
Thus $1/F\sim-2Q/F^2\sim8Q^2/(3F^3)$, and
$1/F^2\sim-4Q/(3F^3)$. These reductions involve only
$Y$-derivatives, so each may be multiplied by a polynomial in the
other four coordinates. Differentiating $F_z^{-1}$ twice gives
\begin{align*}
 \left.P(\theta)F_z^{-1}\right|_{z=1}
 &=\frac5F+\frac{66Q^{[1]}+40Q^{[2]}}{F^2}
               +\frac{80(Q^{[1]})^2}{F^3}\\
 &\sim \frac{8W}{3F^3}.
\end{align*}
For any polynomial $U$ in the four base variables,
\[
 \partial_i\left(\frac{2QU}{F^3}\right)+
 \partial_Y\left(\frac{Y(\partial_i Q)U}{F^3}\right)
     =\frac{\mathcal E_i(U)}{F^3}.
\]
Indeed the terms with $F^{-4}$ cancel, leaving the coefficient
$2-5=-3$ on $(\partial_i Q)U$. As each averaging map preserves $F$,
the averaged derivatives also give exact forms. Applying
\eqref{primitive15} and \eqref{averaged15} yields the factor
$8\cdot18/3=48$ in the first assertion.

For the second assertion the residue is the coefficient of
$d\xi/\xi$ on the right of the base form, with $\xi=Y-Y_+$.
Expansion of $(2Y_++\xi)^{-3}$ gives
\[
 \operatorname{Res}_{Y=Y_+}\frac{dY}{F^3}
       =\frac{6}{(2Y_+)^5}=\frac{3}{16Y_+^5}.
\]
Residue commutes with passage to classes since differentiating in
$\xi$ creates no coefficient of $\xi^{-1}$, and the base part of
the differential takes residues to base differentials. Alternatively,
directly differentiating $Q_z^{-1/2}$ gives
$P(\theta)\Omega_z|_{z=1}=W\omega/Y_+^5$.
The exact base derivatives are now explicit:
\[
        2\partial_i(U/Y_+^3)=\mathcal E_i(U)/Y_+^5 .
\]
In view of \eqref{averaged15}, equation \eqref{primitive15} gives
the factor $18\cdot16/3=96$. This proves both assertions.
\end{proof}

\section{The Frobenius calculation on the quadratic cover}\label{frobs15}
Throughout this section and Section~\ref{beta15}, $p$ is any fixed odd
prime. Here $F$ means $Y^2-Q$ as in Section~\ref{secsurface15}.

\subsection{Series with controlled denominators}
On a principal open set obtained by inverting a polynomial $D$ use
\begin{equation}\label{dagger15}
 p^{-b_0}\sum_{i\ge0}p^i R_i(x,D^{-1}),\qquad
 R_i\in\mathbb Z_p[x,T],\qquad\deg R_i\le c_0(i+1)
\end{equation}
with fixed $b_0,c_0$. Several inverses are allowed by inverting their
product. Equality is equality in the $p$-adic completion after clearing
a fixed power of $p$. We call these controlled series. Differentials
are given by termwise differentiation. On the double cover we invert
$Q$ and adjoin $Y_+$ with $Y_+^2=Q$. This gives a free module with
basis $1,Y_+$ and $dY_+=dQ/(2Y_+)$. Reduction of powers,
differentiation and multiplication preserve the linear degree bound.
The same convention applies to a homotopy parameter.
All denominators $D$ used here are nonzero modulo $p$.
In $R=\mathbb Z_p[\mathbf x,D^{-1}]$ a fraction $H/D^k$ with
polynomial numerator vanishes modulo $p^m$ precisely when every
coefficient of $H$ is divisible by $p^m$. Indeed, reduction modulo
$p$ gives the assertion for $m=1$ by cancellation in a polynomial
domain, and induction gives it for all $m$. On the cover apply
this observation to the two coefficients in the free basis.
Consequently an element of \eqref{dagger15} integral in the
completion admits a presentation with $b_0=0$. For $b_0>0$ combine
the layers $i<b_0$ over a common denominator and cancel $p^{b_0}$,
then reindex the remaining layers.

For integral controlled $R_1$, both $(1+pR_1)^{-1}$ and the branch
of $(1+pR_1)^{1/2}$ congruent to one are controlled by their
binomial expansions. Indeed the coefficients of both expansions are integral
by continuity from nonnegative integer exponents. In $(pR_1)^j$
a term formed from layers $i_1,\ldots,i_j$ has valuation at least
$j+\sum i_k$ and degree at most a constant times this quantity.
For homotopies our initial denominators are independent of $s$,
and further inverses are expanded as above. Integrating a polynomial
in $s$ from zero to one at level $i$ costs at most
$\lfloor\log_p(c_0(i+1)+1)\rfloor$ digits. Regrouping gives
\eqref{dagger15} again. This integral is independent of the
presentation. For a presentation of zero with $b_0=0$, the partial
sum through layer $m-1$ vanishes modulo $p^m$ coefficientwise in
$s$. Its integral therefore has valuation at least
$m-\lfloor\log_p(c_0m+1)\rfloor$, which tends to infinity.

For a closed form $\alpha(s)+ds\wedge\beta(s)$ on a product with
parameter $s$, we have $\partial_s\alpha=d_x\beta$.
Thus the difference of its restrictions at one and zero is
$d_x\int_0^1\beta(s)\,ds$. This applies to the homotopies below.

\subsection{A universal calculation in six coordinates}
On the smooth affine quadric $\mathcal H$ given by $\sum_{i=1}^3 x_i y_i=1$
put
\[
 \Xi=dx_1\wedge dx_2\wedge dx_3\wedge
 (y_1dy_2\wedge dy_3-y_2dy_1\wedge dy_3+y_3dy_1\wedge dy_2).
\]
It is closed by dimension. Putting $x=X$, $y=Z/(X\cdot Z)$ pulls
$\Xi$ back to $\Psi(X,Z)$, as terms differentiating the common
denominator cancel by alternation.

\begin{lemma}\label{kos15}
Let $(x,y)$ be an integral point of $\mathcal H$ over the ring of
controlled functions on a principal open set. If another such point
$(x',y')$ reduces modulo $p$ to $(x^p,y^p)$ componentwise, then
$[\Xi(x',y')]=p^3[\Xi(x,y)]$ modulo the differential of a controlled
form over $\mathbb Q_p$.
\end{lemma}
\begin{proof}
Interpolate the first triple linearly between $x'$ and $x^p$, keeping
the second equal to $y'$ divided by its dot product with the first.
The denominator is one modulo $p$ throughout. With first triple $x^p$
fixed, any two admissible second triples are joined by linear
interpolation. We can therefore use a polynomial second triple.

Set $t_i=x_i y_i$, $m=3p-2$. Expand $(t_1+t_2+t_3)^m$ and assign
each monomial to the first index $i$ at which its exponent is at
least $p$. Such an index exists since $m>3(p-1)$. Let the sum assigned
to $i$ be $G_i=t_i^p H_i$. Thus $\sum G_i=1$ on $\mathcal H$.
The polynomial map is
\[
 x_i\mapsto x_i^p,\qquad y_i\mapsto y_i^p H_i(t).
\]
Where all $x_i$ are invertible,
\[
 \Xi=d\log x_1\wedge d\log x_2\wedge d\log x_3
                 \wedge dt_1\wedge dt_2,\qquad t_3=1-t_1-t_2 .
\]
Indeed terms containing a second $dx_i$ disappear, and the remaining
coefficient is $t_1+t_2+t_3$. The pullback is $p^3$ times this
expression with $dt_1\wedge dt_2$ replaced by $dG_1\wedge dG_2$.

To extend the primitive across the three coordinate hyperplanes,
put $L_i=(1-s)t_i+sG_i$ and
\[
 \alpha=\int_0^1((G_1-t_1)d_tL_2-(G_2-t_2)d_tL_1)\,ds .
\]
Then $d_t\alpha=dG_1\wedge dG_2-dt_1\wedge dt_2$. Its restriction
to each edge $t_i=0$ vanishes since $L_i=0$ there and $\sum L_i=1$.
Write $\alpha=A\,dt_1+B\,dt_2$. Then $t_2\mid A$, $t_1\mid B$ and
$t_3\mid A-B$. On $t_3=0$ the common restriction of $A,B$ is
divisible by $t_1t_2$ since these factors are coprime on that line.
Lift the quotient to a polynomial $C$. After subtracting
$C t_1t_2(dt_1+dt_2)$ the coefficients are divisible by
$t_2t_3,t_1t_3$ respectively. Each term is thus of the form
$C_i t_jt_k\,dt_i$ with $\{i,j,k\}=\{1,2,3\}$. Wedging $\alpha$ on
the left with the three logarithmic differentials gives a regular
form because $t_jt_k$ cancel two denominators and
$dx_i\wedge dt_i=x_i\,dx_i\wedge dy_i$ cancels the third.
With the factor $-p^3$ this gives the required primitive.
The polynomial identity extends from the dense open set by smoothness
and integrality. Pullback and the homotopies prove the lemma.
\end{proof}

\subsection{A lift preserving the beta measure}
Define $\phi$ and $R$ by
\[
 x=(2+h+h^{-1})/4,\qquad
 \phi(x)=(2+h^p+h^{-p})/4,\qquad R(x)=\frac{h^p-h^{-p}}{h-h^{-1}}.
\]
These are polynomials in $x$ over $\mathbb Z[1/2]$ by invariance
under inversion and the recursion for $h^j+h^{-j}$.
Differentiation and squaring give
\[
 \phi'=pR,\quad \phi(1-\phi)=x(1-x)R^2,\quad
 \phi\equiv x^p,\quad
 R\equiv(-1)^{(p-1)/2}\{x(1-x)\}^{(p-1)/2}\pmod p .
\]
Use $(h-h^{-1})^2=-16x(1-x)$ and $4^{p-1}\equiv1\bmod p$ for
the last identity. Apply $\phi$ to $\mathbf x=(a,b,u,v)$, writing
a superscript $\sigma$ for substitution. Let
$\mathcal R=\prod_{x\in\mathbf x}R(x)$, $L=f_1g_1$. Set
\[
 U=\frac{\mathcal R}{M_*^{(p-1)/2}}
          \left(\frac{L^\sigma}{L^p}\right)^{1/2}.
\]
The four signs multiply to one, so $U\equiv1\bmod p$ and
$U^2=Q^\sigma/Q^p$. On the cover use
$\Phi(\mathbf x,Y_+)=(\mathbf x^\sigma,U Y_+^p)$.
On the open set with $FQ$ inverted use the same substitution
with $Y$ in place of $Y_+$, denoted by $\widetilde\Phi$.
It maps $F$ to $U^2(Y^{2p}-Q^p)\equiv F^p\bmod p$.
The inverses needed for this substitution have controlled expansions.
Apply Lemma~\ref{kos15} to each term in the signed average, including
its coordinate substitution. All polynomial coordinates there are
integral and reduction of the composite gives the $p$th power of
the original pair. Theorem~\ref{surface15} yields
\[
 \widetilde\Phi^*[\mathcal P]=p^3[\mathcal P],
 \qquad \mathcal P=\left.P(\theta)\frac{\omega\wedge dY}{F_z}\right|_{z=1}.
\]

\subsection{The residue multiplier}
Adjoin $Y_+$ and write $Y=Y_+(1+\tau)$. Take residues with $d\tau$
on the right. Expand $F^{-1}=Q^{-1}\tau^{-1}(2+\tau)^{-1}$ using
the Taylor series of the last factor. Residues of controlled forms
are controlled since in precision layer $i$ the pole order is
$O(i+1)$ and only that many Taylor terms can contribute. Formally
one may work with Laurent series modulo $p^j$ for each $j$, after
a fixed denominator is cleared, and then take the inverse limit.
This also shows independence of the presentation of a series.
Extraction commutes with base differentiation and kills
differentiation in $\tau$. Under $\widetilde\Phi$ the new coordinate is
\[
 \tau'=(1+\tau)^p-1=\tau^p(1+pV(\tau^{-1})),
 \qquad V\in\mathbb Z_p[\tau^{-1}].
\]
Here $V$ has zero constant term. Expand $(1+pV)^{-1}$ as a
geometric series modulo each $p^m$. This is the inverse determined
by the substitution in the completed Laurent ring. The substitution
on base coefficients is $\Phi^*$ and $\tau'$ depends only on
$\tau$. For $j<0$, the highest possible exponent in
$(\tau')^j\,d\tau'$ is $pj+p-1$, since the correction factor has
only nonpositive exponents. This bound is less than $-1$ for
$j\le-2$. For $j=-1$ the coefficient of $\tau^{-1}d\tau$ is $p$.
For $j\ge0$ there are no negative exponents. Hence
\[
 \operatorname{Res}\bigl(\widetilde\Phi^*\mathcal P\bigr)
       =p\,\Phi^*\bigl(\operatorname{Res}\mathcal P\bigr).
\]
The residues of $dY/F^j$ for $j=1,2,3$ are respectively
$1/(2Y_+),-1/(4Y_+^3),3/(16Y_+^5)$ by direct expansion. Thus
$\operatorname{Res}\mathcal P=\tfrac12 P(\theta)\Omega_z|_{z=1}$.
Dividing the resulting identity by $p/2$ proves
\begin{equation}\label{class15}
 \Phi^*\mathcal W-p^2\mathcal W=d\mathcal E,\qquad
 \mathcal W=\left.P(\theta)\Omega_z\right|_{z=1}
\end{equation}
for a controlled three-form $\mathcal E$ on the cover with $Q$
inverted. We take its odd part under $Y_+\mapsto-Y_+$ since both
terms on the left are odd and the substitutions commute with this
involution.

\section{From a differential identity to a discrete endpoint}\label{beta15}
We now prove the connection between the geometric computation and
the prescribed finite sums. In this section $F$ again denotes the
five-dimensional matrix when used in a row action. We first prove
a coefficient bound which allows arbitrarily many fixed Taylor terms.

\subsection{Uniform shifted coefficient estimates}\label{shiftsec15}
The following calculation keeps track of the third power at the
left endpoint. We give the details because a separate division by
every factorial in a polynomial moment reduction could cost a
number of digits linear in the degree.

Write $c_j=(1/2)_j/j!=B_j/4^j$ for $j\ge0$, where $(x)_j$ is
the rising factorial. Let $\mathcal B$ be the product of the four
normalized beta functionals in $a,b,u,v$, applied coefficientwise
in $z$. In one variable $x$ our convention for any integers $i,j$ is
\[
 \beta(i,j)=\mathcal B_x(x^i(1-x)^j)=
 \begin{cases}
 (1/2)_i(1/2)_j/(i+j)!,&i+j\ge0,\\
 0,&i+j<0 .
 \end{cases}
\]
Here $(1/2)_{-m}=(-4)^m/(m!B_m)$ for $m\ge1$.
Pascal's identity $\beta(i,j)=\beta(i+1,j)+\beta(i,j+1)$,
including $i+j=-1$, makes the convention consistent on the
localization at $x(1-x)$. Indeed common denominators reduce all
relations to polynomial identities. It also gives
\[
 (i+\tfrac12)\beta(i,j+1)=(j+\tfrac12)\beta(i+1,j).
\]
Consequently the beta functional kills the derivative of
$x(1-x)x^i(1-x)^j/\sqrt{x(1-x)}$ after the common density is
removed. This works for Laurent powers of either factor.

For $M_*,f_z,g_z$ as above, denote by $b_N(R)$ the coefficient
\[
 b_N(R)=[z^N]\,\mathcal B\!\left(R(f_zg_z)^{-1/2}\right),
\]
using the binomial expansions with constant coefficient one.

\begin{lemma}\label{shift15}
Fix an odd prime $p$. Suppose $R$ is a polynomial of total degree
at most $m\ge1$ with integral $p$-adic coefficients in
\[
 z,a,b,u,v,\ M_*^{-1},\ f_z^{-1},\ g_z^{-1}.
\]
There is a fixed constant $C$ such that for each integer $L\ge Cm$
there are polynomials $A_L(X)$ of degree at most two over
$\mathbb Q_p$, independent of the positive integer $n$, for which
\[
 b_{n+L}(R)=t_n\big(A_L(n)D_n+O(p^{3r-O(\log(2+L))})\big),
 \qquad r=v_p(n)\ge C\log(2+L).
\]
Their coefficient valuations are at least $-O(\log(2+L))$.
More precisely, on a disc $X\in p^e\Zp$, $e=O(\log(2+L))$, the
expression inside the parentheses before truncation has the exact form
\[
 \mathcal A(n)D_n+n^3\mathcal E(n)D_{n-1},
\]
where both functions of $X=p^e Y$ are restricted series in $Y$
with coefficient valuations at least $-O(\log(2+L))$. All constants
can be chosen independently of $m,L,R$ for fixed $p$.
\end{lemma}

\begin{proof}
\emph{Step 1. Clearing coordinate poles.}
Work term by term and put $Q_z=M_* f_z g_z$.
At a coordinate endpoint write $x$ for the coordinate or its
complement, so the endpoint is $x=0$. Both $f_z,g_z$ are affine in
$x$. Suppress factors independent of $x$ in the density and put
$G(x)=((1-x) f_z g_z)^{-1/2}$, so the density is $x^{-1/2}G(x)$.
Suppose the pole order of $R$ at zero is at most $d$. If $d=0$
no reduction is needed. Otherwise form the finite negative part
\[
 U(x)=\sum_{j=-d}^{-1}\frac{[x^j](R G)}{j+1/2}\,x^j.
\]
The derivative of $x^{1/2}U(x)$ cancels every negative power
in $R G$ after removing $x^{-1/2}$. To realize this cancellation
with permitted denominators, take the negative Laurent part of
$U(x)/((1-x) G(x))$. The factors $G(0)$ cancel. Only integer
inverse powers of $f_z(0),g_z(0)$ can have been added to the
remaining denominators. For $f_z=f_0+x f_1$, replace each
$f_0^{-h}$, $h>0$, by
\[
 \sum_{\ell=0}^{d}\binom{h+\ell-1}{\ell}
        x^\ell f_1^\ell f_z^{-h-\ell},
\]
and make the same replacement for $g_z(0)^{-h}$. These replacements
are correct modulo $x^{d+1}$ before multiplication by negative
powers. Thus the resulting rational function $V$ satisfies
$(1-x)G(x)V(x)=U(x)+O(1)$ at zero.

Now subtract from $R$ the quantity
\[
 \frac{\sqrt{x}}{G(x)}\frac{d}{dx}
           \bigl(x^{1/2}(1-x)G(x)V(x)\bigr).
\]
This changes no $b_N$, by the derivative identity above after
expansion in $z$. The apparent pole at zero cancels. Algebraically,
on a common denominator the numerator is divisible by the required
power of $x$, since the other denominator factors are nonzero at
$x=0$ over the rational function field in the other variables.
Removing this monomial entails no division of coefficients.
No pole is introduced at $x=1$, since the factor $1-x$ absorbs the
logarithmic derivative there. The other coordinate pole orders do
not increase. Thus the eight endpoints may be treated successively.

At each stage the degree and pole orders grow at most by a fixed
multiple of the preceding bound. Indeed there are at most $d$ Taylor
steps, the two affine factors acquire at most $O(d)$ extra powers,
and clearing the remaining denominators uses the maximum exponents
of a fixed list of factors. The binomial expansions of half-integral
powers are integral at odd primes. Only $1/(j+1/2)$ can cost digits,
at most $O(\log(2+d))$. After the fixed number of reductions it
suffices to handle monomials
\[
 z^h a^A b^B u^U v^V f_z^{-e_1} g_z^{-e_2}
\]
with all exponents nonnegative and $O(m)$, at a valuation loss of
$O(\log(2+m))$.

\emph{Step 2. Two-variable moments.}
For $i+j=N$ put
\[
 w_{ij}=c_i c_j\beta(i,j)^2,\qquad
 H(t)=\sum_{i\ge0}\frac{(1/2)_i^3}{i!}t^i,\qquad
 \vartheta=t\,d/dt .
\]
These formal series satisfy
\[
 \vartheta H=t(\vartheta+1/2)^3 H,\qquad
 U_N=[t^N]H^2=(N!)^2\sum_{i+j=N}w_{ij}.
\]
We record the reduction of products of two jets of $H$ to $U_N,U_{N+1},U_{N+2}$.
Set $X_1=\vartheta H$, $X_2=\vartheta^2 H$. Shifting either index up
by one and multiplying by the new index gives
\[
 (N+1)U_{N+1}
 =\sum_{i+j=N}((i+\tfrac12)^3+(j+\tfrac12)^3)(N!)^2 w_{ij}.
\]
The sum of cubes is $((N+1)^3+3(N+1)(i-j)^2)/4$. Thus for
$E_N=(4U_{N+1}-(N+1)^2 U_N)/3$ we obtain
\[
 \begin{aligned}
 [t^N]HX_1&=NU_N/2,&
 [t^N]HX_2&=(N^2U_N+E_N)/4,\\
 V_N=[t^N]X_1^2&=(N^2U_N-E_N)/4,&
 Z_N=[t^N]X_1X_2&=NV_N/2.
 \end{aligned}
\]
Indeed $E_N$ is the moment of $(i-j)^2$ with weights
$(N!)^2w_{ij}$, and the sum of the two indices is $N$.
The differential equation gives
\[
 \vartheta X_2=(t^{-1}-3/4)X_1-\tfrac32 X_2-H/8.
\]
Differentiating $X_1X_2$ and $X_2^2$ in succession yields
\[
 \begin{aligned}
 Y_N=[t^N]X_2^2&=(N+3/2) Z_N -V_{N+1}+3V_N/4+NU_N/16,\\
 (N+3)Y_N&=2Z_{N+1}-3Z_N/2-(N^2U_N+E_N)/16.
 \end{aligned}
\]
Substituting and multiplying the resulting difference by $12$ gives
\[
 8(N+2)U_{N+2}-(2N+3)(5(N+1)(N+2)+2)U_{N+1}
          +2(N+1)^5 U_N=0 .
\]
Since $U_0=1$ and $U_1=1/4$, the Domb recurrence proves
$U_N=(N!)^2D_N/16^N$.
For later estimates we keep both possible forward shifts in $Y_N$.
All the product coefficients above are combinations of $U_{N+j}$
for $0\le j\le2$ with polynomial multipliers of bounded degree and
fixed rational denominators.

\emph{Step 3. The general numerator.}
Put $\ell=L-h\ge0$, $N=n+\ell$. The monomial from Step 1 has
coefficient $b_{n+L}$ equal to
\[
 (-1)^N c_{N+U}c_{N+V}
 \frac{A!B!}{(N+1)_A(N+1)_B}
 \sum_{i+j=N}w_{ij}R_1(i)R_2(j),
\]
where
\[
 R_1(i)=\frac{(i+1/2)_A}{A!}
           \frac{(i+1/2)_{e_1}}{(1/2)_{e_1}},\qquad
 R_2(j)=\frac{(j+1/2)_B}{B!}
           \frac{(j+1/2)_{e_2}}{(1/2)_{e_2}}.
\]
This follows by expanding $f_z,g_z$ separately and using the two
beta factors at $a,b$. The polynomial $c_{e_1} R_1$ takes integral
values on $\Zp$ as a product of binomial polynomials, and the same
holds for $c_{e_2}R_2$. Since $v_p(c_j)$ counts carries in doubling
$j$, the two scalar divisions lose only $O(\log(2+m))$ digits.
The sum multiplied by $(N!)^2$ is the coefficient of $t^N$ in
$(R_1(\vartheta)H)(R_2(\vartheta)H)$.

\emph{Step 4. Divided polynomial moments.}
Let $R_0$ have degree $d$ and take integral values on $\Zp$.
Write $\operatorname{pol}$ for the polynomial part at infinity,
$D^{*}_0=R_0$, and for $j\ge1$ define
\[
 D^{*}_j(Y)=(Y+j)\operatorname{pol}\left(
 R_0(Y)\frac{\prod_{l=1}^{j-1}(Y+l)}
                  {\prod_{l=0}^{j-1}(Y+l+1/2)^3}\right).
\]
The last factor $Y+j$ is outside the polynomial part.
Let $T_j$ take the Taylor polynomial of degree two at $-j-1/2$.
Then
\[
 D^{*}_{j+1}
  =(Y+j+1)\frac{D^{*}_j-T_j D^{*}_j}{(Y+j+1/2)^3}.
\]
Indeed for $j\ge1$ the proper fraction discarded inside the
parentheses at step $j$ stays proper after multiplication by
$(Y+j)/(Y+j+1/2)^3$. Thus the next polynomial part is that of
$D^{*}_j/(Y+j+1/2)^3$, computed by removing $T_jD^{*}_j$ from
the numerator. This also proves the formula at $j=0$ directly.
Using $(\vartheta+1/2)^3H=t^{-1}\vartheta H$ and
$R_0(\vartheta)t^{-1}=t^{-1}R_0(\vartheta-1)$ therefore gives
\[
 R_0(\vartheta)H
  =\sum_{0\le j\le d/2}t^{-j}
                 (T_jD^{*}_j)(\vartheta-j)H .
\]
For example, the term remaining before the $j$th division is
$t^{-j}D^{*}_j(\vartheta-j)H$. At each division the degree decreases
by two, which also proves termination.

The three coefficients of $(T_jD^{*}_j)(X-j)$ have valuations at least
\begin{equation}\label{momentloss15}
        -2v_p(j!)-O(\log(2+d)).
\end{equation}
To see this, the Taylor coefficients of $R_0$ through order two at
every $p$-adic integer have valuations at least $-O(\log(2+d))$.
Indeed the binomial basis coefficients are the integral forward
differences at zero. Translate each binomial using Vandermonde's
identity and use
$\binom{X}{s}=(-1)^{s-1}X\prod_{i=1}^{s-1}(1-X/i)/s$ for $s\ge1$.
For $j\ge1$ the same argument applied to
$\prod_{l=1}^{j-1}(Y+l)=(j-1)!\binom{Y+j-1}{j-1}$
adds $v_p((j-1)!)\ge v_p(j!)-O(\log(2+j))$ to that lower bound.
At a pole $Y=-l-1/2$, $0\le l<j$, the other denominator factors
have total valuation $3v_p(l!(j-1-l)!)\le3v_p(j!)$.
Each derivative through order two costs only $O(\log(2+j))$ more,
since each remaining difference is a nonzero integer of size at
most $j$. This bounds all three principal part coefficients as in
\eqref{momentloss15}. Subtract these principal parts and evaluate
through order two at $-j-1/2$. Their denominators are again powers
of nonzero integers of size at most $j$ with bounded exponents.
The original fraction there satisfies the same bound, using
$3v_p(j!)$ for its denominator. Multiplication by the
outer $Y+j$ is integral. This proves \eqref{momentloss15}.

For two reductions at indices $j_1,j_2$ the coefficient to extract
is $t^{N+j_1+j_2}$ in a product of two jets. Step 2 gives only
$U_{N+J}$, $J=j_1+j_2+i$ with $0\le i\le2$. After division by
$(N!)^2$ its factorial ratio is $(N+1)_J^2$. This compensates
the two factorial losses in \eqref{momentloss15}, as made precise
on a disc below.

\emph{Step 5. A uniform disc for forward shifts.}
Take $H_0$ to be the maximum of $L,\ell+J,\ell+U,\ell+V,
\ell+A,\ell+B$ over the finitely many terms in this calculation.
Only shift lengths enter $H_0$, which is $O(L+1)$ independently
of $n$. Take $e\ge1$ minimal with $p^e>2(H_0+2)$.
Then $e=O(\log(2+L))$. Write $n=p^e Y$. For a series in $Y$ we
measure valuation by the infimum over its coefficients.
Every factor $n+i$, or $n+i-1/2$, in these shifted products is
a nonzero constant times a restricted unit of valuation zero with
integral inverse. Indeed its constant has valuation less than $e$.
Thus $c_{n+\ell+U}/c_n=(n+1/2)_{\ell+U}/(n+1)_{\ell+U}$
has nonnegative valuation, by evaluation at $n=0$. The same holds
with $V$. The ratio $A!/(N+1)_A$ costs
$v_p\binom{\ell+A}{A}=O(\log(2+L))$ digits and likewise for $B$.
Finally $(N+1)_J^2$ gains at least $2v_p(J!)$ digits, enough since
$J!\,/\, (j_1!j_2!)$ is integral.
For clarity, put $C_h(n)=(n+1/2)_h/(n+1)_h$.
For the monomial of Step 1 the full expression before the Domb
shifts is
\[
\begin{aligned}
 \frac{b_{n+L}(R)}{t_n}
 &=(-1)^\ell C_{\ell+U}(n) C_{\ell+V}(n)
       \frac{A!B!}{(N+1)_A(N+1)_B} \\
 &\quad\times\sum_{j_1,j_2,i}
   \frac{(N+1)_J^2}{16^{\ell+J}}
   P_{j_1,j_2,i}(N+j_1+j_2) D_{n+\ell+J}.
\end{aligned}
\]
Here $J=j_1+j_2+i$, $0\le i\le2$, and the polynomial
multipliers from Steps 2--4 have coefficient valuations at least
$-2v_p(j_1!)-2v_p(j_2!)-O(\log(2+m))$. On the chosen disc the
net factorial contribution to the lower bound is
\[
 2v_p\binom{\ell+J}{J}
 +2v_p\left(\frac{J!}{j_1!j_2!}\right)\ge0.
\]
This computation also applies when $n=0$, with $D_{-1}=0$.

For $0\le l<p^e$ we also have
\begin{equation}\label{forward15}
 D_{n+l}=A_l(Y)D_n+Y^3 E_l(Y)D_{n-1}
\end{equation}
with $A_l,E_l$ integral restricted series. To verify this, use the
two by two step matrix $B(x)$ and the matrix $U(x)$ of
Section~\ref{ortho}, using Section~\ref{analytic16} for
the two small primes. The inverse of $U$ is integral.
$\det U(x)=64^{(p-1)x}$, by the recurrence and reflection in
Section~\ref{ortho}. The uniqueness argument at three requires
only the bounded inverse noted in Section~\ref{analytic16}.
Write $B_l(x)=B(x+l-1)\cdots B(x)$ with $B_0=I_2$.
For $l=pj+i$, $0\le i<p$, the intertwining identity gives
\[
 B_l(p^e Y)= B_i(p^eY+pj)\,
 U(p^{e-1}Y+j) B_j(p^{e-1}Y) U(p^{e-1}Y)^{-1}.
\]
The first factor uses only unit denominators. Induction on $e$
therefore proves integrality, starting with $l=0$ for $e=0$.
For $l>0$, in the original product the rightmost factor
$B(n)$ has second column divisible by $n^3$ as an analytic germ
at zero, and no later factor has a pole there. The integral second
column thus has zero coefficients through degree two in $Y$.
This proves \eqref{forward15} without a product of denominator
losses. Replacing $Y^3$ by $n^3/p^{3e}$ costs $3e$ digits.

Combining these estimates and using $t_n=(-1)^n c_n^2/16^n$
gives the claimed restricted series with the stated logarithmic loss.
Truncating the first series after degree two in $n$ loses at most
$3e$ additional digits in the error term, since $v_p(Y)=r-e$.
The second series already has the factor $n^3$. This proves the
lemma.
\end{proof}

\subsection{Deforming the exact relation}
For one variable the regularization in the preceding lemma has the
following uniform bound. For $i,j\ge0$ the value is integral by the
Laurent constant term description, and for $s>0$, $j\ge s$,
\begin{equation}\label{betaeval15}
           \beta(-s,j)=(-1)^s c_j\binom js/c_s .
\end{equation}
Thus poles of order $O(m+1)$ cost $O(\log(m+2))$ digits, independently
of the positive indices. This also proves coefficientwise continuity
for controlled series with these poles in layer $m$.
Indeed if two presentations agree, after clearing a fixed denominator
put the difference of their partial sums through layer $m-1$ over
$M_*^{c(m+1)}L_z^{c(m+1)}$ for a sufficiently large fixed $c$.
The numerator is divisible by $p^m$ by reduction modulo $p$ and
induction, since the common denominator is nonzero modulo $p$.
Expansion in $z$ preserves this divisibility as $L_0=1$.
For each coefficient regularization then costs only
$O(\log(m+2))$ digits. The difference of the evaluations tends
to zero even though the functional on unrestricted Laurent
polynomials need not be bounded.

Write $L_z=f_zg_z$, $L=L_1$ and $Q_z=M_*L_z$. In the controlled
algebra with $M_*L_z$ inverted, adjoin a symbol $Y_z$ satisfying
$Y_z^2=Q_z$ and use $\omega/Y_z$ as a basis for odd top forms.
Specialization at $z=1$ sends $Y_z$ to $Y_+$. Separately, for
coefficient extraction an odd top form $H_z\omega/Y_z$ is read as
$H_zL_z^{-1/2}$ with the binomial expansion at zero. These two
operations do not require evaluating that expansion at one.

Put
\[
 \begin{aligned}
 V_z&=\sqrt{L_z}\,P(\theta)(L_z^{-1/2}),&
 V_z^*&=V_{z^p}(\mathbf x^\sigma),\\
 J_z&=L_{z^p}(\mathbf x^\sigma),&
 C_z&=L_z^{-(p-1)/2}\left(J_z/L_z^p\right)^{-1/2}.
 \end{aligned}
\]
Here $V_z$ is rational with denominator dividing $L_z^2$ and the
substitution in $V_z^*$ is made after differentiation. Since
$J_z-L_z^p$ is divisible by $p$, the binomial series for the last
factor of $C_z$ is controlled. The same argument gives controlled
inverses of $J_z$. Relative to $\omega/Y_z$, lifts of $\mathcal W$
and $\Phi^*\mathcal W$ have respective coefficients $V_z$ and
$p^4 C_zV_z^*$. In fact
\[
 \frac{p^4\mathcal R\,Y_+}{U Y_+^p}
   =p^4 L^{-(p-1)/2}\left(L^\sigma/L^p\right)^{-1/2}
   =p^4 C_1 .
\]
In the formal expansion at zero,
$C_zL_z^{-1/2}=J_z^{-1/2}$, since both sides have the same square
and constant coefficient one.

Write $\omega_i$ for the signed form omitting $dx_i$ from $\omega$,
with $dx_i\wedge\omega_i=\omega$. Choose controlled presentations
of the coefficients of $\mathcal E$ relative to $\omega_i/Y_+$,
and replace $L$ in their denominators by $L_z$, obtaining $H_{i,z}$.
Define
\[
 \mathcal E_z=\sum_i H_{i,z}\frac{\omega_i}{Y_z},
 \qquad
 d_{\mathbf x}\mathcal E_z=T_z\frac{\omega}{Y_z},
 \qquad
 T_z=\sum_i\left(\partial_i H_{i,z}
        -\frac{\partial_i Q_z}{2Q_z}H_{i,z}\right).
\]
For the coefficient calculation we have
\[
 L_z^{-1/2}T_z=
 \sum_i \left(\partial_i-\frac{\partial_i M_*}{2M_*}\right)
                   \bigl(L_z^{-1/2}H_{i,z}\bigr).
\]
Each coefficient of each layer on the right has only coordinate
poles, so its beta functional vanishes by the derivative identity
preceding Lemma~\ref{shift15}. This remains true in the limit by
\eqref{betaeval15}, since the pole orders in layer $i$ are
$O(i+1)$ and the binomial coefficients are $p$-integral.

By \eqref{class15} the controlled coefficient
$B_z=p^4C_z V_z^*-p^2 V_z-T_z$ specializes to zero at one.
We claim that $B_z=(z-1)A_z$ with $A_z$ controlled. We justify division
by $z-1$ without adding a fixed pole at $L=0$.
For a controlled sum $B_z$ vanishing at one, clear a fixed power of
$p$ and write its $i$th layer over $M_*^{c(i+1)}L_z^{c(i+1)}$
with a sufficiently large integer $c$. The numerator includes $p^i$.
At each step carry forward the specialization at one of the current
numerator. More precisely, if the passed numerator is $R_{i-1}$,
initially zero, add $M_*^c L_z^c R_{i-1}$ to the layer numerator
and denote the value of the new numerator at one by $R_i$.
It is divisible by $p^{i+1}$ since it represents the specialization
of the partial sum and all remaining layers have that divisibility.
Localization cannot change polynomial coefficient divisibility,
as the denominator is nonzero modulo $p$ and the polynomial ring
modulo $p$ is a domain. Subtract $R_i$ and divide the remaining
numerator by $z-1$ over the coefficient ring. All degrees stay
linear, and the carried fractions tend to zero. This proves the
assertion by telescoping.

Put $G(z)=\sum_{k\ge0}t_kD_kP(k)z^k$.
The beta functional on polynomials is unchanged by substitution of
$\phi$ in each variable since raising each Laurent variable to its
$p$th power preserves the constant term. Applying \eqref{period15}
and taking coefficients gives, for positive $N$,
\begin{align}
 p^4G(z^p)-p^2G(z)&=(z-1)\mathcal B(L_z^{-1/2}A_z),\label{boundseries15}\\
 p^2 S(N)-p^4 S(\lceil N/p\rceil)
      &=[z^{N-1}]\mathcal B(L_z^{-1/2}A_z).\label{cut15}
\end{align}
The last line follows by summing coefficients from zero through
$N-1$. No value of the infinite series $G$ at one is being assumed.

\subsection{Jets of a true endpoint}\label{jets15}
We make precise the passage from a coefficient estimate to a local
expansion at integer indices tending to zero. Write
\[
 v_n=\binom{D_n}{D_{n-1}},\quad
 \mathcal S(n)=S(pn)-p^2S(n),\quad
 \mathcal J(n)=\mathcal S(n)/t_n .
\]
For $n=0$ set the sums equal to zero and $v_0=(1,0)^{\mathsf t}$.

\begin{lemma}\label{asy15}
There is a unique formal row $J(X)=(A(X),X^3 B(X))$ over
$\mathbb Q_p$, with $A(0)=0$, such that for each fixed positive
integer $a$ and every fixed $d\ge0$,
\begin{equation}\label{asym15}
 \mathcal J(ap^r)=J_{\le d}(ap^r)v_{ap^r}
                 +O_{a,d}\big(p^{(d+1)r-O_d(\log(r+2))}\big).
\end{equation}
The subscript denotes truncation in total degree in $X$. Here and below
a lower bound on valuation in an error term may include a constant
depending on $p$. The assertion does not yet require convergence
of the formal row at a nonzero argument.
\end{lemma}
\begin{proof}
Fix an integer $m$ and truncate the controlled $A_z$ of
\eqref{cut15} before layer $m$. This is a polynomial of degree
$O(m+1)$ in the generators of Lemma~\ref{shift15}, with a fixed
denominator. The discarded terms in any regularized coefficient have
valuation at least $m-O(\log(m+2))$ by \eqref{betaeval15}. Choose $L$ an integer multiple of $m+1$
with constant multiplier large enough for Lemma~\ref{shift15}.
Use $N=pn+L+1$ in \eqref{cut15}.
The right side has index $pn+L$, so the exact disc assertion of
that lemma applies with $pn$ in place of $n$. On the left subtract
the two finite tails with indices
\[
 pn,\ldots,pn+L,\qquad n,\ldots,n+\lfloor L/p\rfloor
\]
respectively, retaining the factors $p^2,p^4$ and their signs.
Divide by $p^2 t_n$.

Here are the bounds for these operations. For either initial
index $b=n,pn$, the individual ratios $t_{b+j}/t_b$ have integral
restricted expansions on the disc in Step 5, enlarging $e$ by a
constant if needed, by the same rising-factorial calculation. The
Domb factors have \eqref{forward15}. To change $pn$ to $n$, use
\begin{equation}\label{Jtransfer15}
 t_{pn}v_{pn}=t_n\,\mathcal U(n)v_n,\quad
 \mathcal U(X)=w_0^{(p-1)X} b(X)^2 U(X).
\end{equation}
Here $b(X)$ is the complete central ratio of \eqref{pairinit}, and
$U(X)$ is \eqref{U10}. The notation $b(X)$ in this formula concerns
a scalar function only. Its square and the unit power are integral
restricted series. The off-diagonal entries of $\mathcal U$ are
multiples of $X^3$ and $\mathcal U(0)=I_2$.
At $3,5$ this argument only uses the two-entry calculation,
including its reflection, and does not invert $5/2$.
The conclusions at $3,5$ follow from the same complete ratios,
the two-entry expansion and the reflection argument as in
\eqref{forward15}. Division by $t_n$ in the discarded error costs
$2v_p(B_a)$ at $n=ap^r$, independently of $r$.

More explicitly, write $A_z^{<m}$ for the truncation and let
$\mathcal C_m(X)$ be the row provided by Lemma~\ref{shift15}, so
$b_{k+L}(A_z^{<m})=t_k\mathcal C_m(k)v_k$ on its disc.
For $h\ge0$ put
\[
 \mathcal T_h(X)=\sum_{i=0}^h \frac{(-1)^i}{16^i}
 \left(\frac{(X+1/2)_i}{(X+1)_i}\right)^2
 P(X+i)(1,0)B_i(X).
\]
Then $t_k\mathcal T_h(k)v_k=S(k+h+1)-S(k)$.
Since $\lceil(pn+L+1)/p\rceil=n+\lfloor L/p\rfloor+1$, the row
obtained by subtracting the tails is
\[
 J_m(X)=\big(p^{-2}\mathcal C_m(pX)-\mathcal T_L(pX)\big)
               \mathcal U(X)+p^2\mathcal T_{\lfloor L/p\rfloor}(X).
\]
In particular the exact discarded error is
$b_{pn+L}(A_z-A_z^{<m})/(p^2t_n)$.
This formula holds at zero as well, since all the rising factorials
in the denominators there are nonzero.

Consequently there is a row $J_m(X)$ with second entry divisible
by $X^3$, restricted on $X=p^{e_m}Y$ for $e_m=O(\log(m+2))$,
whose coefficients in $Y$ have valuations at least
$-O(\log(m+2))$. For every fixed $a>0$ and $r\ge e_m$,
\[
 \mathcal J(ap^r)=J_m(ap^r)v_{ap^r}
                +O_a(p^{m-O(\log(m+2))}).
\]
The same argument works at $n=0$ with the forward expansions at
zero and $t_0=D_0=1$. In particular the constant coefficient in
the first entry tends to zero.

We verify stabilization of each fixed Taylor coefficient, since a
disc shrinking with $m$ alone would not suffice. Write
$J_{m+1}-J_m=\sum_{j\ge0} d_{m,j}X^j$.
Its coefficients satisfy
$v(d_{m,j})\ge-C(j+1)\log(m+2)$ for a constant $C$ independent of
$m,j$. At $a=1,2$ the matrix with columns $v_{p^r},v_{2p^r}$ has
uniformly bounded inverse for large $r$ by Section~\ref{ortho}
and Section~\ref{analytic16}. At five the same determinant is a unit
since its residue is $-12$ up to sign.
For each fixed $j$ we show $v(d_{m,j})\ge\epsilon_j m$ for all
large $m$, with some $\epsilon_j>0$. Suppose the preceding bounds
hold through $j-1$ and put $\epsilon=\min(1,\epsilon_0,\ldots,
\epsilon_{j-1})$, taking $1$ at the first step. Evaluate both
differences at $r=\lfloor\epsilon m/(2j+4)\rfloor$.
Divide each by $(ap^r)^j$. The terms of lower degree then have
valuation at least $\epsilon m-jr$, the error of the two evaluations
at least $m-jr-O(\log(m+2))$, and the sum of all higher terms at
least $r-O_j(\log(m+2))$.
In detail, with $V_r=(v_{p^r}\ v_{2p^r})$ these two scalar
estimates bound the row $d_{m,j}V_r$. For $i>j$ the contribution
in either entry is bounded in valuation from below by
\[
 (i-j)(r-C\log(m+2))-C(j+1)\log(m+2),
\]
whose minimum occurs at $i=j+1$ for large $m$. Thus no convergence
of $V_r$ is needed. Its inverse loses at most one digit at three
and none at the other odd primes.
Applying the bounded inverse now proves
the desired bound, for instance with $\epsilon_j=\epsilon/(4j+10)$.
This proves coefficientwise convergence to a formal row $J$.
To deduce \eqref{asym15}, take $m$ a sufficiently large fixed multiple
of $r+1$ for the finitely many coefficients through degree $d$.
The remaining series evaluated at $ap^r$ has valuation at least
$(d+1)r-O_d(\log(r+2))$ by the disc bound. Uniqueness follows by
taking the first nonzero coefficient of a difference and evaluating
at $a=1,2$ with the same bounded inverse.
\end{proof}

\subsection{Extending the jets and removing a polynomial remainder}
\begin{thm}[Exact eigenrow]\label{eigen15}
For $p=3$ and for every prime $p\ge7$ one has
\[
                     PF=p^2P .
\]
In particular $[P,v]=0$ for every generalized eigenrow of
$F$ with eigenvalue of valuation greater than two. If that space
has dimension two, this proves both orthogonality identities in
any basis of the space.
\end{thm}
\begin{proof}
Fix such a prime. In the matrix transfer formula write
\[
 S_x(pn)=S_{xF}(n)+t_n E_x^*(n)v_n,\qquad
 E_x^*(X)=(X^5Y_x(X),X^3R_x(X)).
\]
The endpoint series are restricted by Section~\ref{dred} and at
three by Section~\ref{sec3new}. Put $b=P(F-p^2I)$.
Lemma~\ref{asy15} gives a formal row for $S_b(n)/t_n$ by subtracting
$E_P^*$. Its second entry is divisible by $X^3$.

Let $W$ be the span of the rows $bF^j$, $j\ge0$. If a row $x$ has
a formal expansion $J_x$ in the sense of \eqref{asym15} for
$S_x(n)/t_n$, then $xF$ has the expansion
\begin{equation}\label{Jiter15}
 J_{xF}(X)=J_x(pX)\mathcal U(X)-E_x^*(X).
\end{equation}
This follows from \eqref{Jtransfer15} and the transfer identity
at $n=ap^r$, retaining any fixed degree. Uniqueness gives a linear
map $x\mapsto J_x$ on $W$, including when the generating rows satisfy
relations. In particular every second component is still divisible
by $X^3$.

We next prove that the expansion is actually a restricted series.
Take a basis of $W$, write $C$ for the matrix expressing the
transformed basis rows in this basis, and collect the formal rows
and endpoints into matrices $J_W,E_W$. The zero-dimensional case
already proves the theorem. Otherwise $C$ is invertible because
$F$ is invertible. We have
\[
 C J_W(X)=J_W(pX)\mathcal U(X)-E_W(X).
\]
Choose $d$ so large that $\|C^{-1}\|p^{-d}\|\mathcal U\|<1$ in
the maximum coefficient norm. Keep the degrees $<d$ of the
formal answer fixed. On restricted tails of degree at least $d$,
substitution on the right, left multiplication by $C^{-1}$ and
discarding degrees below $d$ is a contraction. Its fixed point
produces a restricted solution. This solution agrees formally.
A first differing degree $k\ge d$ would give a matrix $A$ satisfying
$A=p^k C^{-1}A\mathcal U(0)$, impossible by the strict norm bound.
Thus every $J_x$ is restricted on the full unit disc.

There is also no undetected error at nonzero integer arguments.
For the column $Z(n)$ of differences
$S_x(n)-t_nJ_x(n)v_n$ in the chosen basis,
\eqref{Jiter15} gives $Z(pn)=C Z(n)$. For fixed $n>0$,
\eqref{asym15} and convergence of the full rows give
$v(Z(p^rn))\ge(d'+1)r-O_{n,d'}(\log(r+2))$ for every fixed $d'$.
Choose $d'$ with $p^{d'+1}>\|C^{-1}\|$. Then
$Z(n)=C^{-r}Z(p^rn)$ tends to zero, proving exact equality for
every $n$. This step is why an estimate to arbitrarily many fixed
orders was needed.

Put $J_x(X)=(A(X),X^3B(X))$ and use $Q_{\rm D}(X)=2(2X+1)(5X(X+1)+2)$.
On taking the difference from $n$ to $n+1$ and dividing by $t_n$,
the left side is $x(n)D_n$. The coefficient of $n^3D_{n-1}$ on
the right after substituting the recurrence is
\[
              -64H(n)\frac{A(n+1)}{(n+1)^5}-B(n),
 \qquad H(n)=-(2n+1)^2/64 .
\]
It must vanish identically by the two-entry uniqueness proof in
Section~\ref{ortho}, after clearing denominators. Since $H(-1)$
is a unit, $X^5\mid A(X)$ in the restricted series ring. Set
$Y=A/X^5$. The other coefficient gives
\[
 x(X)=H(X)\big(Q_{\rm D}(X)Y(X+1)+(X+1)B(X+1)\big)-X^5Y(X),
\]
where
\[
 B(X)=-64H(X)Y(X+1).
\]
Consequently $x=-K_{w_0}Y$ in the notation of Section~\ref{ortho}.
The scalar remainder of such an expression is zero by continuous
polynomial division. The leading coefficient $5/2$ is a unit at
every prime now considered. But $x$ has degree at most four and
is its own remainder. This proves $W=0$, hence $b=0$.

Finally, if $v$ belongs to the sum of generalized eigenspaces
with eigenvalues of valuation greater than two, then
$vU_0^j\to0$ by the binomial formula on each Jordan block.
Extend scalars to a finite splitting field if needed. Since
$PU_0=P$, the isometry gives $[P,v]=[P,vU_0^j]\to0$.
In particular $[P,v_1]=[P,v_2]=0$ for any two such rows.
\end{proof}
\subsection{The fifth prime and the global quotient}\label{fifth15}
\begin{proof}[Integrality and reduction of the normalized law]
At five, Lemma~\ref{asy15} with $A(0)=0$ shows
$S(5^{r+1})-25S(5^r)\to0$. It follows that $S(5^r)\to0$:
once the difference is divisible by $5^m$ the recurrence gains
two digits at a time until precision $m$ is reached.
Since $S_1(5^r)=\ell(T^r e)$ is a unit, this gives
$\psi(P)=\lim_r S(5^r)/S_1(5^r)=0$. By Step~4 of
Section~\ref{fiveL15} we obtain
$v_5(\mathcal S(5^r))\ge2r+2$.
As $D_{5^r}$ and $t_{5^r}$ are units by digit factorization,
\eqref{asym15} now forces the linear coefficient of $A$ to vanish too.

Write $A_2=[X^2]A$. With $c_r=5^{-2r}S(5^r)$ we have
\[
 c_{r+1}-c_r=5^{-2}t_{5^r}D_{5^r}A_2
             +O(5^{r-O(\log(r+2))}).
\]
The factors $t_{5^r}D_{5^r}$ converge by \eqref{Jtransfer15} since
$\mathcal U(0)=I_2$. Hence the differences converge. In the lattice
of Section~\ref{fiveL15}, $P=qP\in\mathcal M$ and
$c_r=5 f(R^r P)$. Apply Step 5 of that section to
$x=(R-I)^2P\in\mathcal M$. We have
$f(R^r x)=(c_{r+2}-2c_{r+1}+c_r)/5\to0$, whence
$R^r x\in5^r\mathcal M$. Put $y=(R-I)P$. The differences of
$R^r y$ therefore tend to zero. The ultrametric inequality and
completeness give a limit $y_\infty$ fixed by $R$.
In fact $y_\infty=0$. Modulo five, the image of $R$ is the plane
with distinct eigenvalues $1,-1$ of Step 3. Suppose $y_\infty\ne0$. The sequence $R^r P-r y_\infty$ is Cauchy as its successive
differences tend to zero. Its limit $z$ satisfies
$(R-I)z=y_\infty$. Thus $z,y_\infty$ would span an invariant
two-dimensional space on which $R$ has characteristic polynomial
$(T-1)^2$. Its intersection with $\mathcal M$ is a lattice of rank
two. Indeed two independent coordinate evaluations on this space
bound the denominators in any chosen basis, and the intersection
contains the span over $\mathbb Z_5$ of the displayed two vectors.
By saturation its reduction injects into $\mathcal M/5\mathcal M$.
The reduction acts invertibly on that two-dimensional subspace, so
the subspace lies in the image plane of Step 3. This contradicts
the two distinct eigenvalues on that plane. Thus $y_\infty=0$.
We have proved $c_{r+1}-c_r\to0$, hence convergence of $c_r$.
In particular the convergence follows from the observation
on the residual plane before any endpoint calculation.
The next subsection proves \eqref{global15} at three and five,
using this convergence at five and the eigenrow at three.
We spell out the remaining integrality implication to separate it
from the small-prime computation. Once $N_p(n)$ is integral,
\[
 S(pn)-p^2 S(n)\in p^3n^3t_n\mathbb Z_p .
\]
If $S(n)\in n^2t_n\mathbb Z_p$, the same inclusion for $pn$
follows since $v_p(t_{pn})=v_p(t_n)$. For $pa+i$ with $0<i<p$
use the two cases in the proof of Theorem~\ref{tests}. The lower
endpoint at $pa$ suffices for $i\le(p-1)/2$. Otherwise the
upper endpoint at $p(a+1)$ suffices, using the assertion at
$a+1<pa+i$. The case $a=0$ starts from $S(0)=0$ and $S(1)=5$.
This proves integrality at the small primes by strong induction.
For $p\ge7$, $P(F/p^2)^j=P$ for every $j$, so Theorem~\ref{tests}
gives $v_p(S(n))\ge2v_p(nB_n)$ at all lengths. Together with
Section~7 this gives \eqref{pos15}.
The exact endpoint at $p\ge7$ gives
\[
 N_p(n)=E_P(n)/(M p^3)
   \equiv (\rho_P/(M p^3))D_{n-1}\pmod p.
\]
At one, $N_p(1)=(S(p)-5p^2)/(4p^3)$ and $D_0=1$.
It follows that \eqref{dilation} at length one is equivalent
to \eqref{dilation} at all lengths. The same equivalence holds at
three and five by the normalized law proved below. Together with
Section~\ref{compact16}, this proves \eqref{pos15}, the small-prime cases of
\eqref{global15} and, for every $p\ge7$, the identity
\begin{equation}\label{atone15}
 N_p(n)\equiv\frac{S(p)-5p^2}{4p^3}D_{n-1}\pmod p.
\end{equation}
In particular \eqref{lastgoal15} will imply \eqref{global15}.
\end{proof}

\subsection{Short certificates for the two small primes}\label{compact16}
For $p=3,5$ put
\[
 B(a)=\frac{S(p(a+1))-S(pa)}{t_a}-p^2P(a)D_a.
\]
We use the restricted coefficient pair on $D_a,a^3D_{a-1}$.
In each component the coefficient of $X^j$ has valuation at least
$\lfloor j/2\rfloor$. At three this is Step~1 of
Section~\ref{sec3new}. Here is the estimate at five. At degree bound
$s+1$ in a summed factorial logarithm the valuation is at least
\[
 s-v_5(s)-\lfloor\log_5(s+1)\rfloor+{\bf1}_{4\nmid s}
 \ \ge\ (s+1)/2+1/4.
\]
For $1\le s\le8$ the left sides are $2,3,4,3,4,6,7,7$.
For $s\ge9$ use $s-2\log_5(s+1)$, checking the inequality
at nine and differentiating. Exponentiating $r$ factors costs at most
$r/4$. The short factors, integral affine substitutions and unit powers
preserve the resulting half-degree bound. The moments and their
reduction at five are integral. The subtracted polynomial is divisible
by $5^2$ and has degree two.

Define $J_0^*=0$ and
\[
 J_n^*=t_n n^3\big(n^2Y(n)D_n+R_1(n)D_{n-1}\big),
 \qquad n\ge1.
\]
Here $Y,R_1$ are local names for the following polynomials.
\[
\begin{array}{c|ll}
 p&Y(X)/p^3&R_1(X)/p^3\\\hline
 3&-2+3X&4-3X-4X^2-3X^3\\
 5&25(9-5X-5X^2)&-304-140X+175X^2-125X^3+125X^4 .
\end{array}
\]
In this subsection $J_n^*$ denotes these short endpoints only.
The two restricted coefficient series of
\[
 b(a)=B(a)-(J_{a+1}^*-J_a^*)/t_a
\]
are divisible in coefficient norm by $p^m$, where $m=5$ at
three and $m=7$ at five. We detail a finite verification over
$\mathbb Q$. For $0\le a<2J$ let $b$ be the column of the displayed
values and form the square matrix with rows
\[
 G_a=\left((a^jD_a)_{0\le j<J},\ (a^{j+3}D_{a-1})_{0\le j<J}\right),
 \qquad 0^0=1.
\]
Writing $v$ for minimum entry valuation, the exact computations are
\[
\begin{array}{c|rrrrr}
 p&J&T=\lfloor J/2\rfloor+v_p(J!)&v(G^{-1})&v(G^{-1}b)&m\\\hline
 3&24&22&-16&5&5\\
 5&20&14&-7&7&7
\end{array}
\]
For reproducibility compute $B_k,D_k,t_k$ from their defining sums
and products for $0\le k<2pJ$. In row $a$ take
\[
 b_a=\frac{\sum_{k=pa}^{pa+p-1}t_kP(k)D_k-J_{a+1}^*+J_a^*}{t_a}
                 -p^2P(a)D_a.
\]
Row-reduce $[G\mid I\mid b]$ over the rationals to
$[I\mid G^{-1}\mid G^{-1}b]$. The last two blocks give the
indicated minima by taking the numerator valuation minus the
denominator valuation. These operations are also implemented in
\texttt{check\_compact.py}.

To justify the precision, expand the two coefficients of $B$ in
$\binom Xj$. The coefficient of index $j$ has valuation at least
$\lfloor j/2\rfloor+v_p(j!)$ by the integral Stirling numbers.
Indeed $X^k=\sum_{j\le k}j!\,{\left\{\begin{smallmatrix} k\\j\end{smallmatrix}\right\}}\binom Xj$
with integral Stirling numbers, and the monomial coefficients tend
to zero. Conversely $\binom Xj$ has coefficients in $(j!)^{-1}\mathbb Z$.
The endpoint difference has coefficient polynomials of degree less
than $J$ by Section~\ref{dred}. Consequently the tails of $b$ at
indices $j\ge J$ have values divisible by $p^T$ at every nonnegative
integer and monomial coefficients divisible by
$p^{\lfloor J/2\rfloor}$. If $u$ is the vector of monomial
coefficients of the two retained polynomials, then
$Gu-b\in p^T\mathbb Z_p^{2J}$. Since $T+v(G^{-1})\ge m$,
the table gives $u\in p^m\mathbb Z_p^{2J}$. Restoring the tails
proves the coefficient assertion.

\paragraph{Application at three and five.}
At three $J_n^*$ has the endpoint shape of Section~\ref{dred}.
Its difference reduces to zero by reversing the two polynomial
eliminations there. The pivot $5/2$ is a unit at three.
The endpoint reduction preserves $3^5$ in coefficient norm.
Its polynomial remainder on $b$ is zero since $PF=9P$ and it kills
every endpoint difference. Hence
\[
 S(3n)-9S(n)-J_n^*\in 3^5n^3t_n\mathbb Z_3.
\]
At five write $y$ for the coefficient pair of $b$, so that
$y\in5^7\mathcal B$. Use $T$, $R=T/25$, $\psi$, $\ell$ and
$\mathcal M$ of Section~\ref{fiveL15}. The convergence of
$c_r=5^{-2r}S(5^r)$ gives
\[
 25^{-r}\ell(T^r y)=25(c_{r+1}-c_r)-25^{-r}J_{5^r}^*
 \longrightarrow0,
\]
since the last term has valuation at least $r+3$.
The denominator $\ell(T^r e)$ in the definition of $\psi$ is a
unit, so $\psi(y)=0$. Thus $x=y/5^5\in25\ker\psi\subseteq\mathcal M$.
Now $f(R^r x)=5^{-6}25^{-r}\ell(T^r y)\to0$ for $f=\ell/5$. The two visible eigenvectors
in the reduction of $R$ give $R^r x\in5^r\mathcal M$ by Step~5 of
Section~\ref{fiveL15}. Hence $T^r x\in5^{3r}\mathcal B$ for all $r$.
For completeness, apply induction on length to all
$x_j=5^{-3j}T^jx$ at once. At a multiple $5a$ one has
$S_{x_j}(5a)=125 S_{x_{j+1}}(a)$. At $5a+i$ with $i=1,2$
start at $5a$ and add terms of valuation at least $2v_5(B_a)$.
For $i=3,4$ start at $5(a+1)$ and subtract the remaining terms,
each of valuation at least $2+2v_5((a+1)B_{a+1})$.
The endpoint has at least this valuation since it has valuation
at least $3+3v_5(a+1)+2v_5(B_{a+1})$ by induction.
These are the carry formulas from the complete and incomplete
central ratios. The zero sum starts the lower case at $a=0$.
Thus the induction gives
$S_x(n)\in n^3t_n\mathbb Z_5$, so
\[
 S(5n)-25S(n)-J_n^*\in 5^5n^3t_n\mathbb Z_5.
\]
In both cases the normalized error is therefore zero modulo $p^2$
for every length, regardless of the valuation of $nB_n$.

For each prime under consideration recall
$r(X)=-128q_p+64p(2X+1)q_p^2$.
At five the polynomial table gives $Y/125\equiv0$ and
$R_1/125\equiv r\pmod{25}$. Since $M=-256$, this gives
\eqref{twodigits15} at five. At three $D_j\equiv1\pmod3$
by digit factorization, and
\[
 D_{3a}\equiv D_a,\qquad D_{3a+1}\equiv4D_a,\qquad
 D_{3a+2}\equiv D_a\pmod9 .
\]
The two outer congruences follow from Lemma~\ref{neigh} and
$B_{3a}/B_a\equiv1\pmod9$. For the middle one use the Domb
recurrence at $3a$. Thus
$n^2 D_n/D_{n-1}\equiv n^2(1+3n)\pmod9$,
including $3\mid n$ since both sides then vanish. Substitution gives
\[
 \frac{M N_3(n)}{D_{n-1}}-r(n)
 \equiv n^2(1+3n)(-2+3n)+4-3n-4n^2-3n^3-(1+6n)
 \equiv 3(1+n^2+n^3)\pmod9.
\]
The parenthesis vanishes modulo three when $n\equiv1\pmod3$
and equals one otherwise. Since $M\equiv-1\pmod3$, the correction
to $r(n)D_{n-1}/M$ is $-3$ in the latter two classes.

\section{Evaluation of the boundary term}\label{lastsec15}
We give an alternative formulation of the last prime congruence which
separates it from the homogeneous operator. Fix $p\ge7$, put
$h=(p-1)/2$, $H(k)=-(2k+1)^2/64$, and
$Q_{\rm D}(k)=2(2k+1)(5k(k+1)+2)$. With $\theta=z\,d/dz$ define
\[
 \mathcal L_x=(\theta+x)^5
       -z H(\theta+x)Q_{\rm D}(\theta+x)
       +64z^2 H(\theta+x)(\theta+x+1)H(\theta+x+1).
\]
Thus $\mathcal L_0$ is the scalar equation of Section~\ref{ortho}
at variable $w=-z/256$. For $x\in p\mathbb Z_p$, there is a unique
polynomial $I_x$ of degree at most $h$ with zero constant term
over $\mathbb Z/p^2\mathbb Z$ satisfying
\[
                      \mathcal L_x I_x=(1+2x)^2 z .
\]
Define $T(x)=(P(\theta+x)I_x)(1)$. Then
\begin{align}
 \rho_P&\equiv-p^3 T(0)\pmod{p^5},\label{rhoinhom15}\\
 S(p)-5p^2&\equiv \frac{p^3}{64}\,4^{1-p}T(p)\pmod{p^5}.
 \label{vinhom15}
\end{align}
In particular \eqref{lastgoal15} is equivalent to
\begin{equation}\label{rem15}
                    T(p)\equiv64(4^{p-1}-1)/p\pmod{p^2}.
\end{equation}

To check this, take $v_i,L_i$ from Section~\ref{seven12} with the
same $x$ in the short recurrence. The coefficient of $z^i$ in
$I_x$ is $L_i v_i$ for $1\le i\le h$. Indeed the first such
coefficient is $(2x+1)^2/(x+1)^5$. Multiplying the recurrence for
$v_i$ by $(x+i)^2 L_i$ gives the coefficient equation since
$L_i/L_{i-1}=H(x+i-1)/(x+i)^2$ as a rational function.
The two remaining equations at $h+1,h+2$ have a factor
$H(x+h)$ divisible by $p^2$. All solved diagonal entries $(x+i)^5$
are units, which proves uniqueness. The terms with $h<i<p$ in the
short block also vanish modulo $p^2$ due to the same factor. In fact
for $x=-p/2$ that factor vanishes exactly, so the polynomial
differential equation at this particular shift holds over $\mathbb Q$.

Use the matrix $U$ of \eqref{U10} and $b(a)=B_{pa}/B_a$.
We first record the coefficientwise congruences
\[
 c,b\equiv1,\qquad l,f\equiv0,\qquad
 g(a)\equiv64^{(p-1)a}\pmod{p^3}.
\]
As in the proof of \eqref{unred14}, the complete factorial ratios are one modulo $p^3$ by the
summed logarithm in Lemma~\ref{cubic}. In a nonzero digit $i$ of
$D_{pa}$ the factor $p^2a^2$ of Lemma~\ref{block} gains another
$p$ from one of the two complementary central ratios unless
$i=(p-1)/2$. For that digit $2k-1=p(2a-2u-1)$ supplies it.
The moment reduction and the divisions removing shifted terms
preserve this divisibility. This proves the assertion for $c,l$.
Reflection gives $g(a)=64^{(p-1)a}c(-a)$ and
$f(a)=-64^{(p-1)a}l(-a)/64$.

Let $C,L$ be the block coefficients on $D_a,a^3D_{a-1}$.
Writing the block as in \eqref{twoinput}, and using the exact
eigenrow in the endpoint reduction, gives the two equalities
\begin{align*}
 C&=b^2(Xc+p^3a^6Vf)
    =p^2P+H\big(Q_{\rm D}Y_1(a+1)+(a+1)R_1(a+1)\big)-a^5Y_1,\\
 L&=b^2(Xl+p^3Vg)=-64H Y_1(a+1)-R_1 .
\end{align*}
Unshifted arguments are $a$. These are identities of restricted
series by two-entry uniqueness in Section~\ref{ortho}, applied
to the difference row $(\Delta C,a^3\Delta L)$ before cancelling
$a^3$ in the series ring. In particular both hold at zero.
Section~\ref{dred} gives $Y_1,R_1\in p^3\mathbb Z_p\langle X\rangle$.
Since $b^2c$ is a unit, the first identity gives $X\equiv0\pmod{p^2}$
coefficientwise. Hence
\[
 C\equiv X,\qquad L\equiv p^3\,4^{(1-p)a}T(pa)\pmod{p^5}.
\]
For the second congruence use the factor $H(pa+h)$ at every
digit above $h$, and the identity
\[
 M^{(1-p)a}64^{(p-1)a}=4^{(1-p)a}.
\]

Here the representative of $T(pa)$ is the restricted series
$\sum_{i=1}^h P(pa+i)L_i(pa)v_i(pa)$ obtained from the short
solutions. In particular the congruence is coefficientwise.
Modulo $p^5$ the right sides for $C,L$ have degrees at most four and one,
respectively. Indeed the short factors have unit denominators
and expand in $pa$, and the coefficient of degree $j$ in the unit
power has valuation at least $j-v_p(j!)$, at least five for
$j\ge5$ and $p\ge7$. Thus the pair has weight at most four
at this precision. The integral elimination of Section~\ref{dred}
then uses $R_1$ alone. It follows that
\[
 Y_1(a)\equiv0,\qquad
 -R_1(a)\equiv p^3\,4^{(1-p)a}T(pa)\pmod{p^5}.
\]
The first assertion follows at $a=0$. At $a=1$ use
$t_1=-1/64$, $D_0=1$ and $D_1=4$ in the endpoint to obtain
\eqref{vinhom15}. Finally
$4^{1-p}=(1+pq_p)^{-2}$ implies
$(1-4^{1-p})/p\equiv2q_p-3p q_p^2\bmod p^2$, proving the
equivalence with \eqref{rem15}. In particular the desired normalized
law modulo $p$ is equivalent to $T(0)\equiv128q_p\bmod p$.
We now evaluate the shifted expression modulo $p^2$.

\subsection{The finite adjoint and the triangular sum}\label{boundary15}
We work initially in $\mathbb Q[[s]]$, retaining the constant and
linear terms. Put
\[
 c_{j,s}=\frac{(1/2+s)_j}{(1+s)_j},\qquad c_j=c_{j,0},\qquad
 d_m=\frac{2}{(2m+1)c_m}.
\]
Here $(a)_j=\prod_{\ell=0}^{j-1}(a+\ell)$ and the empty product is one.
For $k\ge0$ write $K=k+s$, $n=-K-1/2$, and set
\begin{align*}
 t_{k,i,m}(s)&=c_i c_{k-m,s}c_{k+1+i,s}
                  (-1)^{m-i}\binom{K+1/2}{m-i}d_m,\\
 J_k(s)&=\sum_{m=0}^{k}\sum_{i=0}^m t_{k,i,m}(s),\qquad
 J_{-1}(s)=J_{-2}(s)=0 .
\end{align*}
The binomial denotes the falling product divided by $(m-i)!$.
One way to recognize the unshifted sum is the coefficient
\[
 J_k(0)=[q^{2k+1}r^0]\int_0^1
 \frac{r(1-q r y)^{k+1/2}}
 {\sqrt{(1-r^2 y)(1-y)(1-qr)(1-q/r)}}\,dy .
\]
In this formal expansion take powers $i,m-i,k-m,k+1+i$ of
$r^2y,qry,qr,q/r$ respectively. These are all the possible choices
by the two exponent equations, so only finitely many terms enter.
The integral of $y^m/\sqrt{1-y}$ is $d_m$, as follows from $d_0=2$
and the ratio $(m+1)/(m+3/2)$ by integration by parts.

The identity needed here is
\begin{align}
 \mathcal R_k(s)&:=16 n^3 J_k(s)+Q_{\rm D}(n)J_{k-1}(s)
       +4(n+1)^3 J_{k-2}(s)+P(n)c_{k,s}^2
       \equiv0\pmod{s^2}.\label{adjoint15}
\end{align}
We first derive its consequence for $T$. In this calculation $T$ is
lifted to the rational function $\sum_{i=1}^h P(x+i)L_i(x)v_i(x)$.
Set $x=-h-1/2-s$ and in the $i$th term take $k=h-i$, so $n=x+i$.
Reversing the factors gives
\[
 \frac{(x+1/2)_i}{(x+1)_i}=\frac{c_{k,s}}{c_{h,s}},
 \qquad L_i(x)=(-1/16)^i\frac{c_{k,s}^2}{c_{h,s}^2}.
\]
Put $M_k=(-16)^{k+1}J_k(s)$ for $k\ge0$ and $M_{-1}=M_{-2}=0$.
Multiplication of \eqref{adjoint15} by $-(-16)^k$ yields
\[
 (-16)^k P(n)c_{k,s}^2\equiv
 n^3M_k-Q_{\rm D}(n)M_{k-1}+64(n+1)^3 M_{k-2}\pmod{s^2}.
\]
Use $v_{-1}=v_0=0$ and suppress the argument $x$ of $v_i$. Shifting
the second and third sums by one and two positions respectively gives
\begin{align*}
 (-16)^h c_{h,s}^2 T(x)
 &\equiv\sum_{i=1}^h v_i
    \{(x+i)^3M_{h-i}-Q_{\rm D}(x+i)M_{h-i-1}
      +64(x+i+1)^3 M_{h-i-2}\}\\
 &=\sum_{i=1}^h M_{h-i}
    \{(x+i)^3v_i-Q_{\rm D}(x+i-1)v_{i-1}
      +64(x+i-1)^3v_{i-2}\}\\
 &=-64 M_{h-1}\pmod{s^2}.
\end{align*}
The last bracket is $-64$ for $i=1$ and zero for $i\ge2$ by
the short recurrence. Thus
\begin{equation}\label{Tshift15}
       T(-h-1/2-s)\equiv-64 J_{h-1}(s)/c_{h,s}^2\pmod{s^2}.
\end{equation}
For $h=(p-1)/2$ both sides of \eqref{Tshift15} belong to
$\mathbb Z_p[[s]]$. Indeed all $x+i$ on the left are units at $s=0$.
On the right the largest subscript in $c_{j,s}$ is $2h-1<p$,
$2m+1\le2h-1$, and $c_h$ and the $c_m$ in $d_m$ are units.
Consequently \eqref{Tshift15} holds modulo $p^2$ upon substitution
of any $s\in p\mathbb Z_p$. We need no integrality of the auxiliary
rational certificates used to establish \eqref{adjoint15}.

\subsection{Interior telescoping and the lower corner}
In the following polynomial identities $K,i,m$ are indeterminates.
Set
\begin{align*}
 A&=K+i+1/2,\qquad B=K-m-1/2,\qquad D=A(A-1)B(B-1),\\
 E&=D(K+1/2)(K-1/2),\\
 r_1&=(K-m)(K+i+1)(K-m+i+1/2),\\
 r_2&=(K-m-1)(K+i)(K-m+i-1/2),\\
 C&=16 n^3 E+Q_{\rm D}(n)r_1(A-1)(B-1)(K-1/2)
                      +4(n+1)^3r_1r_2.
\end{align*}
Use the two polynomials $U,V$ in the accompanying file
\texttt{wz\_terms.tsv}. A row $(j,a,b,c,e)$ contributes
$(e/16)K^a i^b m^c$ to $U$ if $j=0$ and to $V$ if $j=1$.
A subscript $[a,b]$ on a polynomial or rational function means
evaluation at $(i,m)=(a,b)$, leaving $K$ unchanged. The two
polynomial checks are
\begin{align}
 m C={}&-i(K+i+1)(K-m+i+1/2)U
        -(i+1/2)(m-i)(A-1)U_{[i+1,m]}\notag\\
       &-(m-i)(m+1/2)(B-1)V
        -m(K-m)(K-m+i+1/2)V_{[i,m+1]},\label{WZid15}\\
 0={}&2(K+1/2)\{C_{[0,0]}+K(K+1/2)V_{[0,1]}\}
                 +(K+1)P(n)E_{[0,0]}.\label{WZcorner15}
\end{align}
For reproducibility, \texttt{boundary.py} checks both by expansion in
$\mathbb Q[K,i,m]$. An alternative specification of the same
certificate is to insert all monomials of total degree at most
$6,8$ for $U,V$ respectively into \eqref{WZid15}, ordered by
increasing $(j,a,b,c)$ lexicographically. Collecting the coefficients
of $K^a i^b m^c$ gives $328$ equations in $249$ unknowns. Multiply
by $2048$ to clear denominators. Take the $228$ pivot columns of
the coefficient matrix in this order modulo $1000003$, set the
other unknowns to zero, and solve the resulting system over
$\mathbb Q$. This gives $72$ and $67$ nonzero coefficients,
respectively. The option \texttt{--recover} carries out these
operations and compares every coefficient with the given file.
Only the two exact polynomial equalities are used below.

For convenience the following table gives the full coefficient
lists of the same two polynomials. A vector $(d_0,\ldots,d_r)$
in row $(a,b)$ denotes the coefficient
$\sum_{\ell=0}^r d_\ell K^\ell$ of $i^am^b$ in the indicated
column. Omitted rows vanish.
{\scriptsize\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rr|ll}
a&b&16U&16V\\ \hline
0&0&(3,1,-32,-112,640,-848,320)&(-170,309,406,-456,-208,-624,-96,640)\\
0&1&(-1048,822,596,-544,1840,-1696)&(438,-1336,164,800,1264,96,-1088)\\
0&2&(-1948,1148,-96,-1216,2656)&(-140,1020,-760,-928,-128,512)\\
0&3&(336,352,1168,-1952)&(-144,8,384,0,-64)\\
0&4&(80,-464,736)&(16,-32)\\
0&5&(96,-64)&0\\
1&0&(1053,-816,-776,736,-928,544)&(-479,-1856,0,0,0,0,1728)\\
1&1&(1758,-304,-2208,2704,-2176)&(1796,396,0,0,0,-2752)\\
1&2&(-1572,976,-2496,2656)&(-764,1640,0,0,1152)\\
1&3&(-344,496,-1088)&(-432,-544,0,-128)\\
1&4&(-160,64)&(64)\\
2&0&(156,208,-352,-288,256)&(-958,-5072,0,0,0,1600)\\
2&1&(1136,1032,-624,-960)&(1380,3736,0,0,-2304)\\
2&2&(1480,1184,992)&(-16,0,0,768)\\
2&3&(-80,-288)&(-48,0,-64)\\
3&0&(-780,376,48,32)&(-1948,-1744,0,0,576)\\
3&1&(-2008,-240)&(1168,688,0,-704)\\
3&2&(48,-32)&(-256,-128,128)\\
4&0&(72,-48)&(-1056,1040,0,64)\\
4&1&(192)&(96,-96,-64)\\
5&0&0&(240,-96)\\
\end{array}
\]
}

Now fix $k\ge2$, take $K=k+s$ and abbreviate $t_{k,i,m}(s)$ to
$t_{i,m}$. Wherever the shifted terms lie in their respective
triangles, cancellation of the defining products gives
\begin{align*}
 \frac{t_{k-1,i,m}(s)}{t_{i,m}}&=\frac{r_1}{AB(K+1/2)},\\
 \frac{t_{k-2,i,m}(s)}{t_{i,m}}&=\frac{r_1r_2}{E},\\
 \frac{t_{i+1,m}}{t_{i,m}}
 &=-\frac{i+1/2}{i+1}\frac{A+1}{K+i+2}
                         \frac{m-i}{K-m+i+3/2},\\
 \frac{t_{i,m+1}}{t_{i,m}}
 &=-\frac{K-m}{B}\frac{K-m+i+1/2}{m-i+1}
                      \frac{m+1}{m+3/2}.
\end{align*}
For example, the three factors of the first quotient are
$(K-m)/B$, $(K+i+1)/A$, and $(K-m+i+1/2)/(K+1/2)$.
For $1\le m\le k$ set
\[
 F_{i,m}=t_{i,m}\frac{i(K+i+1)(K-m+i+1/2)U}{mE},\qquad
 G_{i,m}=t_{i,m}\frac{(m-i)(m+1/2)(B-1)V}{mE}.
\]
Put $F_{m+1,m}=0$. Define the additional row of $G$ by
\[
 G_{i,k+1}=-t_{i,k}\left[
       \frac{(K-m)(K-m+i+1/2)V_{[i,m+1]}}{E}
                         \right]_{[i,k]}\qquad (0\le i\le k).
\]
This is the rational continuation of the expression for
$G_{i,m+1}$ obtained using the last quotient. Indeed the ratio
of the shifted $E$ to $E$ is $(B-2)/B$ for the $m$ shift
and $(A+1)/(A-1)$ for the $i$ shift. Inserting these ratios
and multiplying \eqref{WZid15} by $t_{i,m}/(mE)$ gives
\[
 t_{i,m}C/E=F_{i+1,m}-F_{i,m}+G_{i,m+1}-G_{i,m}
       \qquad(1\le m\le k,\ 0\le i\le m).
\]
Summation first in $i$ and then in $m$ cancels the $F$ terms
because $F_{0,m}=F_{m+1,m}=0$. Since $G_{m,m}=0$, the $G$ terms
leave $\sum_{i=0}^k G_{i,k+1}-G_{0,1}$. Restoring the term at
$m=0$, using the last quotient there, and then using
\eqref{WZcorner15}, we obtain
\begin{align*}
 t_{0,0}(C/E)_{[0,0]}-G_{0,1}
 &=2c_{k,s}c_{k+1,s}\,
       \frac{C_{[0,0]}+K(K+1/2)V_{[0,1]}}{E_{[0,0]}}\\
 &=-P(n)c_{k,s}^2 .
\end{align*}
Here $c_{k+1,s}/c_{k,s}=(K+1/2)/(K+1)$.

To express the original sum in terms of this telescoping identity,
write
\[
 W_1=Q_{\rm D}(n)\frac{r_1}{AB(K+1/2)},\qquad
 W_2=4(n+1)^3\frac{r_1r_2}{E}.
\]
We have $C/E=16n^3+W_1+W_2$ on the entire triangle. The actual
$J_{k-1}$ omits the row $m=k$, and $J_{k-2}$ omits both
$m=k$ and $m=k-1$. Subtracting those extra terms explicitly gives
\begin{align}
 \mathcal R_k(s)
 ={}&\sum_{i=0}^k\left\{ G_{i,k+1}
                - t_{i,k}(W_1+W_2)_{[i,k]}\right\}
     -\sum_{i=0}^{k-1}t_{i,k-1}(W_2)_{[i,k-1]}.\label{edgeerror15}
\end{align}
Each surviving term has a factor $s=K-k$. Establishing the
cancellation of its linear coefficient is essential for
\eqref{adjoint15}.

\subsection{Cancellation at the moving upper edge}\label{edge15}
We prove $\mathcal R_k(s)=O(s^2)$ in $\mathbb Q[[s]]$.
The two initial cases are short. Direct substitution gives
\[
 J_0(s)=1+s+O(s^2),\qquad
 J_1(s)=-1/6-11s/36+O(s^2).
\]
Indeed $J_0(s)=2c_{1,s}$ and
$J_1(s)=2c_{1,s}c_{2,s}+\tfrac43(-(3/2+s)c_{2,s}+c_{3,s}/2)$.
Inserting these expressions with the two negative indices zero
gives \eqref{adjoint15} through first order. Take $k\ge2$.

Multiply \eqref{edgeerror15} by $(K+1/2)(K-1/2)$.
At $m=k$ all contributions have a factor $K-k=s$.
At $m=k-1$ the extra term involves $K-m-1=s$. Thus in the
coefficient of $s$ the remaining factors may be taken at $K=k$.
Use $A,B,D,r_1,r_2,n$ at $K=k$ and write
$[g]_j$ for evaluation at $m=j$ after the indicated cancellations.
Put $w_i=t_{k,i,k}(0)$. The ratio $t_{k,i,k-1}(0)/w_i$ is
\[
 \lambda_i=-\frac{(k-i)(k+1/2)}{2k(i+3/2)}.
\]
The ratios of the factors involving $k-m$, the signed binomial
and the final beta moment are $1/2$, $-(k-i)/(i+3/2)$ and
$(k+1/2)/k$, respectively. At $i=k$ the term is absent
and $\lambda_k=0$ agrees with this convention.

The coefficient of $s$ in the scaled residual is therefore
$\sum_{i=0}^k w_i E_i$, where
\begin{align*}
 E_i={}&-\frac{(i+1/2)V(k,i,k+1)}{[D]_k}
 -Q_{\rm D}(n)(k-1/2)\left[\frac{r_1}{(k-m)AB}\right]_k\\
 &-4(n+1)^3\left(
     \left[\frac{r_1r_2}{(k-m)D}\right]_k
   +\lambda_i\left[\frac{r_1r_2}{(k-m-1)D}\right]_{k-1}\right).
\end{align*}
The first term comes from the upper boundary. The next two terms
remove the extra summands of the first and second shifts at $m=k$.
The term with $\lambda_i$ removes the second shift at $m=k-1$.

Here is a polynomial check of the cancellation. Put
$C_*(i)=\sum_{a=0}^4 b_a i^a$ with
\begin{align*}
 (2k-1)b_0&=192k^5-768k^4-688k^3+572k^2+18k,\\
 b_1&=96k^4+704k^3+1296k^2+76k-12,\\
 (2k-1)b_2&=-704k^4-864k^3-640k^2+456k-12,\\
 b_3&=-64k^2+896k,\qquad b_4=-96k .
\end{align*}
Substitution and collection in $i$ give the rational identity
\begin{equation}\label{edgepoly15}
\begin{aligned}
 \frac{6k(2i+2k-1)(2i+2k+1)}{2i+1}E_i
 &=(i-k)(i+k-1/2)C_*(i+1)\\
 &\quad-i(i+k+1)C_*(i).
\end{aligned}
\end{equation}
To reproduce the coefficients, insert indeterminates $b_a$ and
equate the six coefficients of degrees zero through five after
cancellation. The script \texttt{edge.py} verifies
\eqref{edgepoly15} over the rational function field, including
the previously determined polynomial $V$.

Finally put
\[
 Y_i=\frac{(2i+1)i(i+k+1)C_*(i)}
             {6k(2i+2k-1)(2i+2k+1)} .
\]
Consecutive terms of the top edge satisfy
\[
 \frac{w_{i+1}}{w_i}
 =\frac{(i-k)(2i+1)(2i+2k+3)}
         {2(i+1)(2i+3)(i+k+2)}\qquad (0\le i\le k)
\]
with $w_{k+1}=0$. Substituting this ratio into \eqref{edgepoly15}
gives $w_iE_i=w_{i+1}Y_{i+1}-w_iY_i$. Since $Y_0=0$, the sum
is zero. This proves \eqref{adjoint15}, and hence \eqref{Tshift15}.

The penultimate row has a measurable effect already at $k=2$.
Dividing by $w_0$ on this edge, the three weights are
$1,-7/12,63/400$. The entries $E_i$ are
$-343/5,-14037/70,-2150/7$, with weighted sum zero.
The contributions of the term containing $\lambda_i$, including
its minus sign, are $54,486/7,0$. Their weighted sum is $27/2$.
Omitting that row would therefore leave $-27/2$ in the scaled
linear coefficient after division by the first weight.

\subsection{Evaluation of the shifted double sum}\label{poseval15}
We now evaluate the terminating sum to its two required digits.
Let $p\ge7$, $h=(p-1)/2$, $s\in p\Zp$ and $d=p+2s$.
In this calculation write
\[
 c_a(s)=c_{a,s}=\frac{(1/2+s)_a}{(1+s)_a},\quad c_a=c_a(0),\quad
 H_a=\sum_{j=1}^a\frac1j,\quad
 H_a^{(2)}=\sum_{j=1}^a\frac1{j^2},\quad
 O_a=\sum_{j=1}^a\frac1{2j-1}.
\]
All three empty sums are zero. Recall the normalization
\[
 J_{h-1}(s)=\sum_{i+j+l=h-1}
 c_i c_l(s)c_{h+i}(s)(-1)^j\binom{h-1/2+s}{j}
 \frac{2}{(2i+2j+1)c_{i+j}},
\]
with nonnegative indices. The denominator $c_h(s)$ is a unit.
We will prove
\begin{equation}\label{evaldouble15}
 \frac{J_{h-1}(s)}{c_h(s)^2}
       \equiv H_h+\frac{d}{4}H_h^2\pmod{p^2}.
\end{equation}

\emph{Step 1. The harmonic sums.}
The sum of inverse squares of all nonzero residues vanishes
modulo $p$, by multiplying the summation variable by two.
Pairing $a$ and $p-a$ therefore gives $H_h^{(2)}\equiv0\bmod p$.
Reflection of the odd denominators gives
\[
 O_a\equiv-\frac12(H_h-H_{h-a})\pmod p
 \quad(1\le a\le h).
\]
For the sum of the reflected terms, grouping the pairs by $m=a+b$
gives the exact identity
\[
 \sum_{a=1}^h\frac{H_{h-a}}a
 =\sum_{m=2}^h\sum_{a=1}^{m-1}\frac1{a(m-a)}
 =2\sum_{m=1}^h\frac{H_{m-1}}m=H_h^2-H_h^{(2)}.
\]
In particular
\begin{equation}\label{oddharm15}
 \sum_{a=1}^h\frac{O_a}{a}
 \equiv-\frac12 H_h^{(2)}\equiv0\pmod p.
\end{equation}

\emph{Step 2. The terms at $i=0$.}
For $1\le a\le h$, reversal of $a$ factors gives
\[
 \frac{c_{h-a}(s)}{c_h(s)}
 =c_a\prod_{b=1}^a\frac{1-d/(2b-1)}{1-d/(2b)},\qquad
 (-1)^j\binom{h-1/2+s}{j}
 =\prod_{b=1}^j(1-d/(2b)).
\]
The latter identity uses $h-1/2+s=d/2-1$.
For $i=0$ put $a=j+1$, so $l=h-a$. Since
$2c_a/((2a-1)c_{a-1})=1/a$, the contribution after division
by $c_h(s)^2$ is exactly
\[
 \sum_{a=1}^h\frac1a\,
       \frac{\prod_{b=1}^a(1-d/(2b-1))}{1-d/(2a)}
 \equiv H_h-d\sum_{a=1}^h\frac{O_a}{a}
                  +\frac d2 H_h^{(2)}
 \equiv H_h\pmod{p^2}.
\]
The last step uses $p\mid d$ and \eqref{oddharm15}.

\emph{Step 3. All terms at $i>0$.}
For $1\le i\le h-1$ the extra factors beyond $h$ give
\[
 \frac{c_{h+i}(s)}{c_h(s)}
   =\frac{(d/2)_i}{((1+d)/2)_i}
   \equiv\frac{d}{2}\frac{(i-1)!}{(1/2)_i}
   =\frac{d}{2i c_i}\pmod{p^2}.
\]
Indeed the first factor in the numerator is already divisible
by $p$, and the denominator is a unit. Thus we can use just the
residues of all other factors. Set $a=i+j+1$. Then $l=h-a$,
$c_l(s)/c_h(s)\equiv c_a\bmod p$ and the signed binomial factor
is one modulo $p$. The whole contribution is consequently
\[
 \sum_{a=2}^h\sum_{i=1}^{a-1}
   \frac{d}{2i}\frac{2c_a}{(2a-1)c_{a-1}}
 =\frac d2\sum_{a=1}^h\frac{H_{a-1}}a
 =\frac d4(H_h^2-H_h^{(2)})
 \equiv \frac d4 H_h^2\pmod{p^2}.
\]
This proves \eqref{evaldouble15}, including $d=0$ since the
calculation never divides by $d$.

\emph{Step 4. From the harmonic sum to the Fermat quotient.}
Pairing $a$ and $p-a$ gives $H_{p-1}\equiv-p H_h^{(2)}
\equiv0\bmod p^2$. The binomial theorem gives
\[
 2q_p=\sum_{k=1}^{p-1}\frac{(-1)^{k-1}}k
               \prod_{j=1}^{k-1}(1-p/j)
     \equiv -H_h-p\sum_{k=1}^{p-1}
                  \frac{(-1)^{k-1}H_{k-1}}k\pmod{p^2}.
\]
Here the sum of the terms without the product correction is
$H_{p-1}-H_h$. The unsigned sum of $H_{k-1}/k$ equals
$(H_{p-1}^2-H_{p-1}^{(2)})/2$, zero modulo $p$. Subtracting twice
the even part and using \eqref{oddharm15}, we obtain
\[
 \sum_{k=1}^{p-1}\frac{(-1)^{k-1}H_{k-1}}k
 \equiv -\sum_{a=1}^h\frac{H_{2a-1}}a
 =-\sum_{a=1}^h\frac{O_a+H_{a-1}/2}a
 \equiv -\frac14 H_h^2\pmod p .
\]
It follows that $H_h\equiv-2q_p+pH_h^2/4
\equiv-2q_p+p q_p^2\bmod p^2$.

At the required shift $s=-3p/2$ we have $d=-2p$.
Thus the right side of the adjoint evaluation becomes
\[
 -\frac{J_{h-1}(-3p/2)}{c_h(-3p/2)^2}
 \equiv -H_h+\frac p2 H_h^2
 \equiv 2q_p+p q_p^2
 =\frac{4^{p-1}-1}{p}\pmod{p^2}.
\]

\subsection{Proof of the two normalized digits}\phantomsection\label{pfsecond16}
\begin{proof}[Proof of Theorem~\ref{secondprec15}]
For $p\ge7$, the coefficient comparison in the proof of
\eqref{vinhom15} holds at every nonnegative integer $a$.
Indeed the vanishing modulo $p^2$ of $X(a)$ follows from
$PF=p^2P$ and the exact endpoint difference at any $a$, since
$b(a)^2c(a)$ is a unit. We have
\[
 Y_1(a)\equiv0,\qquad
 R_1(a)\equiv-p^3\,4^{(1-p)a}T(pa)\pmod{p^5}.
\]
Use $s=-p/2-pa$ in \eqref{evaldouble15}, so $d=-2pa$.
The adjoint identity gives
\begin{align*}
 T(pa)/64 &\equiv -H_h+paH_h^2/2
      \equiv 2q_p+(2a-1)pq_p^2\pmod{p^2},\\
 4^{(1-p)a} &=(1+pq_p)^{-2a}\equiv1-2apq_p\pmod{p^2}.
\end{align*}
Multiplying gives $R_1(a)\equiv p^3r(a)\bmod p^5$. The exact
formula
\[
 N_p(n)=\frac{n^2Y_1(n)D_n+R_1(n)D_{n-1}}{Mp^3}
\]
therefore proves \eqref{twodigits15} without any loss depending
on $n$.

The short certificates in Section~\ref{compact16} prove the
two remaining cases. This completes the proof.
\end{proof}
\subsection{Derivation of the Main Theorem}\phantomsection\label{pfmain15}
\begin{proof}
Section~\ref{fifth15} and the small-prime calculation in
Section~\ref{compact16} give \eqref{pos15}. Reducing
\eqref{twodigits15} modulo $p$ gives \eqref{global15} because
the correction is present only at three. Setting $n=1$ gives
\[
 S(p)-5p^2=4p^3N_p(1)
 \equiv 4p^3\left(\frac{q_p}{2}-\frac{3p q_p^2}{4}\right)
 =2p^3q_p-3p^4 q_p^2\pmod{p^5}.
\]
This gives \eqref{lastgoal15}, completing the derivation of the stated formulas.
\end{proof}

\section{Examples and scope}
At $p=7$, the two shifts in \eqref{rhoinhom15} and \eqref{vinhom15}
give $T(0)\equiv46$, $T(7)\equiv4\bmod49$. Thus
$S(7)-245\equiv7^3\,4^{-6}\cdot4/64\bmod7^5$.
At $p=3$, direct summation gives $S(3)=15975/4096\equiv99\bmod243$.
The lower bound in \eqref{pos15} is necessary, since at $n=1$
the quotient is $5/4$. We make no claim about the real series in
the remark following the conjecture.

\paragraph{A length with a carry.}
At $p=3,n=2$ the central coefficient is $6$. The defining sums give
\[
 S(2)=5-\frac{71}{16}=\frac9{16},\qquad
 S(6)=\frac{6236033265}{4294967296}.
\]
The factor $(pn)^3B_n^2$ has valuation five, so a direct
calculation of two normalized digits requires seven digits before
division. Indeed
\[
 \frac{-256}{6^3\cdot 6^2}\left(
 \frac{6236033265}{4294967296}-\frac{81}{16}\right)
 =\frac{63815797}{536870912}\equiv 2\pmod 9 .
\]
The first term of \eqref{twodigits15} gives
$(1/2-15/4)D_1=-13\equiv5\bmod9$. Subtracting three is essential.
At $n=3$ the length itself is a multiple of three. The formula
gives $(1/2-21/4)28-3=-136\equiv8\bmod9$.
For comparison the following values are obtained directly from the
defining sums. In each row reduce the three normalized entries
modulo $p^2$ after the exact rational divisions.
\[
\begin{array}{c|r|rrr}
 p&q_p& N_p(1)&N_p(2)&N_p(3)\\\hline
 3&1&5&2&8\\
 5&3&24&6&12\\
 7&9&8&25&28
\end{array}
\]
For the sign and the denominator let $A_0=0$ and use
$A_{j+1}=-256 A_j+P(j)B_j^2D_j$. Then $A_j=M^{j-1}S(j)$
for $j\ge1$. Dividing $(-1)^{j-1}A_j$ by $(j B_j)^2$ for
$j=2,\ldots,7$ gives $1,71,256,9515,51940,1624976$, respectively.
This recurrence provides an integer check independent of the
coefficient reduction.

\clearpage
\subsection{Complete coefficients for the split surface}\label{appsurface15}
This table specifies all $366$ nonzero terms of \eqref{primitive15}.
For the first four columns $(d,i,j,k)$, read the six remaining
entries $m_\ell$ from left to right. Use $L_*=147456$ and
$T_{ijk\ell}=(2a-1)^i(2b-1)^j u^k v^\ell$. Add
$\sum_\ell m_\ell T_{ijk\ell}/(2L_*)$ to $U_a$ for $d=0$
and $\sum_\ell m_\ell T_{ijk\ell}/L_*$ to $U_u$ for $d=2$.
All unlisted entries are zero. The table is grouped by index
to permit verification without any external data file.

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.14}
\begin{tabular}{rrrrrrrrrr}
\toprule
$d$&$i$&$j$&$k$&$m_0$&$m_1$&$m_2$&$m_3$&$m_4$&$m_5$\\
\midrule
$0$&$0$&$1$&$0$&$-1586688$&$3455808$&$-50976$&$-437616$&$0$&$0$\\
$0$&$0$&$1$&$1$&$0$&$-2067552$&$697168$&$362320$&$-17352$&$-480$\\
$0$&$0$&$1$&$2$&$0$&$0$&$-450720$&$-28136$&$-11772$&$648$\\
$0$&$0$&$1$&$3$&$0$&$0$&$0$&$29352$&$1290$&$-6201$\\
$0$&$0$&$1$&$4$&$0$&$0$&$0$&$0$&$2784$&$11418$\\
$0$&$0$&$3$&$0$&$960768$&$-1652832$&$45360$&$27432$&$0$&$0$\\
$0$&$0$&$3$&$1$&$0$&$871968$&$-239672$&$-183944$&$-1656$&$-480$\\
$0$&$0$&$3$&$2$&$0$&$0$&$-95760$&$310408$&$-19332$&$0$\\
$0$&$0$&$3$&$3$&$0$&$0$&$0$&$-32064$&$34728$&$0$\\
$0$&$0$&$3$&$4$&$0$&$0$&$0$&$0$&$7296$&$0$\\
$0$&$0$&$5$&$1$&$0$&$-172800$&$181440$&$34560$&$0$&$0$\\
$0$&$0$&$5$&$2$&$0$&$0$&$0$&$0$&$-648$&$-648$\\
$0$&$0$&$5$&$3$&$0$&$0$&$0$&$-18792$&$33438$&$6201$\\
$0$&$0$&$5$&$4$&$0$&$0$&$0$&$0$&$4512$&$-11418$\\
$0$&$1$&$0$&$0$&$-1707648$&$6108288$&$-704256$&$-528336$&$-5760$&$0$\\
$0$&$1$&$0$&$1$&$0$&$-5021568$&$4392672$&$625464$&$-35784$&$0$\\
$0$&$1$&$0$&$2$&$0$&$0$&$-773856$&$1075224$&$76176$&$0$\\
$0$&$1$&$0$&$3$&$0$&$0$&$0$&$3312$&$-1824$&$0$\\
$0$&$1$&$0$&$4$&$0$&$0$&$0$&$0$&$-23712$&$0$\\
$0$&$1$&$2$&$0$&$1202688$&$-2015616$&$-324288$&$0$&$0$&$0$\\
$0$&$1$&$2$&$1$&$0$&$530496$&$-703368$&$-305532$&$27702$&$0$\\
$0$&$1$&$2$&$2$&$0$&$0$&$156672$&$-61806$&$-55404$&$0$\\
$0$&$1$&$2$&$3$&$0$&$0$&$0$&$25428$&$-21432$&$0$\\
$0$&$1$&$2$&$4$&$0$&$0$&$0$&$0$&$29184$&$0$\\
$0$&$1$&$4$&$0$&$0$&$-62208$&$-17280$&$6048$&$0$&$0$\\
$0$&$1$&$4$&$1$&$0$&$95040$&$-20088$&$-8964$&$4050$&$0$\\
$0$&$1$&$4$&$2$&$0$&$0$&$-576$&$68694$&$31140$&$0$\\
$0$&$1$&$4$&$3$&$0$&$0$&$0$&$21948$&$-68088$&$0$\\
$0$&$1$&$4$&$4$&$0$&$0$&$0$&$0$&$-5472$&$0$\\
$0$&$2$&$1$&$0$&$1939200$&$-3843744$&$96336$&$541080$&$0$&$0$\\
$0$&$2$&$1$&$1$&$0$&$3525600$&$-2832360$&$-281064$&$48312$&$1440$\\
$0$&$2$&$1$&$2$&$0$&$0$&$646704$&$-585984$&$-25272$&$-1944$\\
$0$&$2$&$1$&$3$&$0$&$0$&$0$&$-55224$&$133146$&$18603$\\
$0$&$2$&$1$&$4$&$0$&$0$&$0$&$0$&$-8352$&$-34254$\\
$0$&$2$&$3$&$0$&$-960768$&$1652832$&$-52272$&$-34344$&$0$&$0$\\
$0$&$2$&$3$&$1$&$0$&$-1773984$&$1837784$&$454808$&$-16056$&$480$\\
$0$&$2$&$3$&$2$&$0$&$0$&$75888$&$-466432$&$93744$&$0$\\
$0$&$2$&$3$&$3$&$0$&$0$&$0$&$85632$&$-171744$&$0$\\
$0$&$2$&$3$&$4$&$0$&$0$&$0$&$0$&$-7296$&$0$\\
$0$&$2$&$5$&$1$&$0$&$172800$&$-181440$&$-34560$&$0$&$0$\\
\bottomrule
\end{tabular}
\end{center}
\clearpage\subsection*{Split surface coefficients, continued}

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.14}
\begin{tabular}{rrrrrrrrrr}
\toprule
$d$&$i$&$j$&$k$&$m_0$&$m_1$&$m_2$&$m_3$&$m_4$&$m_5$\\
\midrule
$0$&$2$&$5$&$2$&$0$&$0$&$0$&$0$&$1944$&$1944$\\
$0$&$2$&$5$&$3$&$0$&$0$&$0$&$56376$&$-100314$&$-18603$\\
$0$&$2$&$5$&$4$&$0$&$0$&$0$&$0$&$-13536$&$34254$\\
$0$&$3$&$0$&$0$&$1569408$&$-6229248$&$916800$&$518832$&$5760$&$0$\\
$0$&$3$&$0$&$1$&$0$&$5840640$&$-4954776$&$-729468$&$60894$&$0$\\
$0$&$3$&$0$&$2$&$0$&$0$&$998208$&$-1274238$&$-106776$&$0$\\
$0$&$3$&$0$&$3$&$0$&$0$&$0$&$5124$&$-39744$&$0$\\
$0$&$3$&$0$&$4$&$0$&$0$&$0$&$0$&$40128$&$0$\\
$0$&$3$&$2$&$0$&$-1202688$&$2029440$&$324288$&$-5184$&$0$&$0$\\
$0$&$3$&$2$&$1$&$0$&$-594432$&$763632$&$285768$&$-55404$&$0$\\
$0$&$3$&$2$&$2$&$0$&$0$&$-605952$&$627132$&$110808$&$0$\\
$0$&$3$&$2$&$3$&$0$&$0$&$0$&$-21288$&$28272$&$0$\\
$0$&$3$&$2$&$4$&$0$&$0$&$0$&$0$&$-51072$&$0$\\
$0$&$3$&$4$&$0$&$0$&$62208$&$17280$&$-6048$&$0$&$0$\\
$0$&$3$&$4$&$1$&$0$&$-95040$&$20088$&$16740$&$3726$&$0$\\
$0$&$3$&$4$&$2$&$0$&$0$&$226080$&$-469950$&$-105552$&$0$\\
$0$&$3$&$4$&$3$&$0$&$0$&$0$&$-70620$&$194160$&$0$\\
$0$&$3$&$4$&$4$&$0$&$0$&$0$&$0$&$10944$&$0$\\
$0$&$4$&$1$&$0$&$-352512$&$318816$&$-45360$&$-77544$&$0$&$0$\\
$0$&$4$&$1$&$1$&$0$&$-1285248$&$1955480$&$-120136$&$-35928$&$-960$\\
$0$&$4$&$1$&$2$&$0$&$0$&$-195984$&$614120$&$37692$&$1944$\\
$0$&$4$&$1$&$3$&$0$&$0$&$0$&$44664$&$-167874$&$-18603$\\
$0$&$4$&$1$&$4$&$0$&$0$&$0$&$0$&$1056$&$34254$\\
$0$&$4$&$3$&$0$&$0$&$0$&$6912$&$6912$&$0$&$0$\\
$0$&$4$&$3$&$1$&$0$&$902016$&$-1599840$&$-266544$&$22680$&$0$\\
$0$&$4$&$3$&$2$&$0$&$0$&$19872$&$156024$&$-74412$&$0$\\
$0$&$4$&$3$&$3$&$0$&$0$&$0$&$-53568$&$137016$&$0$\\
$0$&$4$&$5$&$2$&$0$&$0$&$0$&$0$&$-1944$&$-1944$\\
$0$&$4$&$5$&$3$&$0$&$0$&$0$&$-56376$&$100314$&$18603$\\
$0$&$4$&$5$&$4$&$0$&$0$&$0$&$0$&$13536$&$-34254$\\
$0$&$5$&$0$&$0$&$138240$&$120960$&$-212544$&$9504$&$0$&$0$\\
$0$&$5$&$0$&$1$&$0$&$-819072$&$562104$&$104004$&$-25110$&$0$\\
$0$&$5$&$0$&$2$&$0$&$0$&$-224352$&$199014$&$30600$&$0$\\
$0$&$5$&$0$&$3$&$0$&$0$&$0$&$-8436$&$41568$&$0$\\
$0$&$5$&$0$&$4$&$0$&$0$&$0$&$0$&$-16416$&$0$\\
$0$&$5$&$2$&$0$&$0$&$-13824$&$0$&$5184$&$0$&$0$\\
$0$&$5$&$2$&$1$&$0$&$63936$&$-60264$&$19764$&$27702$&$0$\\
$0$&$5$&$2$&$2$&$0$&$0$&$449280$&$-565326$&$-55404$&$0$\\
$0$&$5$&$2$&$3$&$0$&$0$&$0$&$-4140$&$-6840$&$0$\\
$0$&$5$&$2$&$4$&$0$&$0$&$0$&$0$&$21888$&$0$\\
$0$&$5$&$4$&$1$&$0$&$0$&$0$&$-7776$&$-7776$&$0$\\
$0$&$5$&$4$&$2$&$0$&$0$&$-225504$&$401256$&$74412$&$0$\\
$0$&$5$&$4$&$3$&$0$&$0$&$0$&$48672$&$-126072$&$0$\\
$0$&$5$&$4$&$4$&$0$&$0$&$0$&$0$&$-5472$&$0$\\
\bottomrule
\end{tabular}
\end{center}
\clearpage\subsection*{Split surface coefficients, continued}

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.14}
\begin{tabular}{rrrrrrrrrr}
\toprule
$d$&$i$&$j$&$k$&$m_0$&$m_1$&$m_2$&$m_3$&$m_4$&$m_5$\\
\midrule
$0$&$6$&$1$&$0$&$0$&$69120$&$0$&$-25920$&$0$&$0$\\
$0$&$6$&$1$&$1$&$0$&$-172800$&$179712$&$38880$&$4968$&$0$\\
$0$&$6$&$1$&$2$&$0$&$0$&$0$&$0$&$-648$&$-648$\\
$0$&$6$&$1$&$3$&$0$&$0$&$0$&$-18792$&$33438$&$6201$\\
$0$&$6$&$1$&$4$&$0$&$0$&$0$&$0$&$4512$&$-11418$\\
$0$&$6$&$3$&$1$&$0$&$0$&$1728$&$-4320$&$-4968$&$0$\\
$0$&$6$&$5$&$2$&$0$&$0$&$0$&$0$&$648$&$648$\\
$0$&$6$&$5$&$3$&$0$&$0$&$0$&$18792$&$-33438$&$-6201$\\
$0$&$6$&$5$&$4$&$0$&$0$&$0$&$0$&$-4512$&$11418$\\
$2$&$0$&$0$&$1$&$-3415296$&$1798976$&$-2497296$&$-346176$&$768$&$0$\\
$2$&$0$&$0$&$2$&$-171712$&$-430656$&$3227760$&$-417004$&$-26328$&$0$\\
$2$&$0$&$0$&$3$&$3224080$&$-2092480$&$-30624$&$927844$&$28296$&$0$\\
$2$&$0$&$0$&$4$&$359856$&$693452$&$-653760$&$-143928$&$26448$&$0$\\
$2$&$0$&$0$&$5$&$3072$&$29748$&$-4608$&$0$&$-29184$&$0$\\
$2$&$0$&$0$&$6$&$0$&$960$&$0$&$0$&$0$&$0$\\
$2$&$0$&$2$&$1$&$1575936$&$287104$&$948240$&$-267552$&$-3072$&$0$\\
$2$&$0$&$2$&$2$&$316288$&$-2184960$&$-582384$&$-342272$&$11712$&$0$\\
$2$&$0$&$2$&$3$&$-1785040$&$1372096$&$-448800$&$541472$&$13248$&$0$\\
$2$&$0$&$2$&$4$&$-106416$&$555712$&$0$&$102912$&$-51072$&$0$\\
$2$&$0$&$2$&$5$&$-768$&$-28992$&$0$&$0$&$29184$&$0$\\
$2$&$0$&$2$&$6$&$0$&$-960$&$0$&$0$&$0$&$0$\\
$2$&$0$&$4$&$1$&$552960$&$585792$&$-825120$&$10368$&$0$&$0$\\
$2$&$0$&$4$&$2$&$-1432512$&$717120$&$675360$&$178956$&$12312$&$0$\\
$2$&$0$&$4$&$3$&$899424$&$-1035936$&$149760$&$-165060$&$-36936$&$0$\\
$2$&$0$&$4$&$4$&$-19872$&$-273132$&$0$&$-17352$&$24624$&$0$\\
$2$&$0$&$4$&$5$&$0$&$6156$&$0$&$0$&$0$&$0$\\
$2$&$1$&$1$&$1$&$-1763328$&$1833216$&$79488$&$-461376$&$0$&$0$\\
$2$&$1$&$1$&$2$&$1763328$&$-2157312$&$699456$&$419904$&$-9216$&$0$\\
$2$&$1$&$1$&$3$&$0$&$324096$&$-765120$&$0$&$9216$&$0$\\
$2$&$1$&$3$&$1$&$1216512$&$-649728$&$-27648$&$27648$&$0$&$0$\\
$2$&$1$&$3$&$2$&$-1216512$&$649728$&$0$&$0$&$0$&$0$\\
$2$&$1$&$5$&$1$&$0$&$172800$&$-181440$&$-34560$&$0$&$0$\\
$2$&$1$&$5$&$2$&$-241920$&$-172800$&$181440$&$34560$&$0$&$0$\\
$2$&$1$&$5$&$3$&$181440$&$0$&$0$&$0$&$0$&$0$\\
$2$&$1$&$5$&$4$&$60480$&$0$&$0$&$0$&$0$&$0$\\
$2$&$2$&$2$&$1$&$0$&$82944$&$0$&$-31104$&$0$&$0$\\
$2$&$2$&$2$&$2$&$0$&$-82944$&$41472$&$-51840$&$0$&$0$\\
$2$&$2$&$4$&$1$&$0$&$-55296$&$0$&$20736$&$0$&$0$\\
$2$&$2$&$4$&$2$&$0$&$55296$&$0$&$0$&$0$&$0$\\
$2$&$3$&$3$&$1$&$0$&$0$&$13824$&$13824$&$0$&$0$\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Code and reproducibility}
\par The extended technical supplement and the exact reproducibility archive (R16) are available at \url{https://doi.org/10.5281/zenodo.25719697}.

The checks use Python with SymPy and python-flint. All
polynomial certificates needed for the proof are printed above.
The distribution contains separate directories for the two
polynomial identities and the independent tests.
\subsection*{Rational reduction on the double cover}
In \texttt{Surface} use Python with SymPy and python-flint.
\begin{verbatim}
python3 surface.py --recover > replay.txt
cmp replay.txt surface.txt
\end{verbatim}
Running without the last option checks \eqref{primitive15} directly
from \texttt{primitive.tsv} with exact polynomial arithmetic. The
option additionally solves the linear system in
Section~\ref{secsurface15} over the rationals and compares the
recovered coefficients with every record in the file. Only the
polynomial identity is needed for the proof.

\subsection*{The finite adjoint and the small prime residues}
In \texttt{Boundary} run
\begin{verbatim}
python3 boundary.py --recover > replay.txt
cmp replay.txt boundary.txt
python3 edge.py > edge_replay.txt
cmp edge_replay.txt edge.txt
\end{verbatim}
The first script verifies \eqref{WZid15} and \eqref{WZcorner15}
over $\mathbb Q$, optionally solving for all the coefficients.
The second clears denominators in \eqref{edgepoly15} and checks
the rational telescoping identity and both end factors.
\subsection*{Independent checks of the printed identities}
In \texttt{Stress}, the following commands work without a device.
\begin{verbatim}
python3 audit_surface.py ../Article/main.tex
python3 audit_shift.py
python3 check_printed.py ../Article/main.tex
python3 check_compact.py
python3 adverse.py
python3 verify_endpoints.py
python3 check_shifts.py
python3 check_stream.py
\end{verbatim}
The first program reads all $366$ terms from the manuscript and
recomputes the Jacobians, the sixteen substitutions, both divergences
and the two residue factors. Its rank test is modular. The identities
themselves are checked over the integers after clearing denominators.
The second checks the moment reductions and the residual matrix at
five. The third reads the two telescoping polynomials from the
printed table and differentiates the two missing rows before
specializing. The next two programs independently reproduce the
rational matrices in Section~\ref{compact16} from binomial sums
and from recurrences, respectively. The latter also checks both
residues for $1\le n\le1200$ at each small prime. The sixth recovers
higher precision from larger block systems as an optional check.

The seventh solves the inhomogeneous equation at $94$ primes,
including $1093$ and $3511$, and checks the shifted triangular
sum directly at $44$ primes and eight shifts per prime, including
$d=0$. The last test uses the two streams described next.

\subsection*{Opposite directions in the finite system}
We tested the displacement in Section~\ref{lastsec15} by evaluating
the same linear functional in opposite directions. For $x=pa$
write $k=x+i$. Let $L$ be the lower triangular matrix of
$\mathcal L_x$ on the coefficients of orders $1,\ldots,h$.
For $u_i=[z^i]I_x$ the system is $Lu=(1+2x)^2e_1$.
Solving $L^{\mathsf t}y=(P(x+i))_{i=1}^h$ gives
$T(x)=(1+2x)^2y_1$. With $y_{h+1}=y_{h+2}=0$ the equation is
\[
 k^5y_i=P(k)+H(k)Q_{\rm D}(k)y_{i+1}
        -64H(k)(k+1)H(k+1)y_{i+2}.
\]
Put $d_{h+1}=1$, $d_i=k^5d_{i+1}$ and $Z_i=d_i y_i$ for
$1\le i\le h$. Set $Z_{h+1}=Z_{h+2}=0$. Multiplying by $d_{i+1}$
gives, since $d_{i+1}/d_{i+2}=(k+1)^5$ when the last term occurs,
\[
 Z_i=P(k)d_{i+1}+H(k)Q_{\rm D}(k)Z_{i+1}
           -64H(k)(k+1)^6H(k+1)Z_{i+2}.
\]
The GPU computes $(1+2x)^2 Z_1$ and $d_1$ modulo $p^2$.
The host divides by the unit $d_1$. Independently the CPU
advances $v_i$ and $L_i$ and sums $P(x+i)L_i v_i$.
Neither computation uses a Fermat quotient.

For each of the $4672$ primes $7\le p\le45000$ we used
$a=0,1,2,p-1,p-2,h,h+1,3$ in that order.
The two ordered streams of $37\,376$ records coincide by digest.
There are $37\,375$ distinct pairs, as $h=3$ at seven.
The last script compares every row with
$64(2q_p+(2a-1)pq_p^2)$ modulo $p^2$.
Deleting $2apq_p^2$ inside the parentheses causes $32\,690$
mismatches. Reversing its sign gives the same count. For instance,
$T(0)=46$ and $T(7)=4$ modulo $49$.
To regenerate the streams in a fresh copy of \texttt{Stress}, use
\begin{verbatim}
g++ -O3 -std=c++17 -fopenmp forward.cpp -o forward
./forward > fresh.txt
cmp fresh.txt forward.txt
nvcc -O3 -std=c++17 -arch=sm_86 backward.cu -o backward
python3 driver.py ./backward > fresh.json
cmp backward.txt forward.txt
\end{verbatim}
The recorded GPU run used an RTX 3050 Laptop and a separate
CUDA enumeration cross-checked by trial division. The portable
driver above uses trial division alone. The streams document
finite controls. The proof uses the two exact polynomial identities
and the evaluation of the shifted sum.

\par\medskip\goodbreak
\section{Provenance statement}
This joint research manuscript was developed with substantial assistance from OpenAI's ChatGPT and Codex in mathematics, writing and testing. Independent human review is pending. No formal verification or priority claim is made.

\end{document}